\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{microtype,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Canonical algebra rigidity in positive characteristic}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Canonical algebra rigidity and arithmetic Iitaka subadditivity over curves in positive characteristic},
  pdfkeywords={canonical algebra, Iitaka subadditivity, absolute Frobenius, elliptic curves, positive characteristic}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\kk}{\kappa}
\newcommand{\kb}{\kappa_{\mathrm{bir}}}
\newcommand{\OO}{\mathcal O}

\newcommand{\Spec}{\operatorname{Spec}}

\newcommand{\trdeg}{\operatorname{trdeg}}

\newcommand{\Var}{\operatorname{Var}}

\newcommand{\Q}{\mathbb Q}
\newcommand{\PP}{\mathbb P}

\newcommand{\simq}{\sim_{\Q}}

\allowdisplaybreaks[2]
\begin{document}
\title{Canonical algebra rigidity and arithmetic Iitaka subadditivity over curves in positive characteristic}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Let $f:X\to B$ be a fibration between smooth projective varieties over an algebraically closed field of characteristic $p>0$, where $B$ is a curve of positive genus. Suppose that the generic fibre over $k(B)$ has a regular projective birational model with nef and big canonical divisor. We prove arithmetic Iitaka subadditivity. When $B$ is elliptic and equality holds, a single multiplication isogeny trivializes the slope-zero parts of the pluricanonical direct images in every degree, compatibly with multiplication. On the normalization of the base change, the full direct-image algebra of the pulled-back canonical line is constant. The inclusion of coefficient rings realizes the larger ring as the integral closure of the smaller one, with a common conductor element and a uniform Frobenius power bound. The proof uses absolute Frobenius trace to construct birational linear systems with a fixed vanishing divisor, without assuming finite generation of the canonical ring. For threefolds with arithmetic generic fibre of general type, the inequality holds in particular in characteristics $2$, $3$ and $5$. In the elliptic equality case for threefolds, the absolute and relative canonical algebras are finitely generated, and relative nefness of $K_X$ implies semiampleness.
\end{abstract}
\noindent\textbf{Keywords:} Canonical algebra; Iitaka subadditivity; arithmetic generic fibre; absolute Frobenius trace; elliptic curve; positive characteristic.

\noindent\textbf{2020 Mathematics Subject Classification:} 14E30, 14G17, 14D06, 14F17.

\section{Introduction}\label{sec:introduction}
Let $k$ be an algebraically closed field of characteristic $p>0$. By a fibration we mean a projective surjective morphism $f:X\to Y$ of normal integral varieties with $f_*\OO_X=\OO_Y$. Write $K=k(Y)$ and $P=X_\eta$. For $X$ smooth, the arithmetic generic fibre $P$ is regular, but it can lose normality after extension to $\overline K$. In particular, the canonical dimension of $P$ can exceed the Kodaira dimension of a smooth projective model of the geometric generic fibre. This distinction matters for the strong form of Iitaka's inequality
\[
 \kappa(X)\geq\kappa(Y)+\kappa_{\mathrm{bir}}(P),
\]
which fails in general in positive characteristic \cite{CEKZ}. Here $\kb(P)$ denotes the minimum of $\kk(W,K_W)$ over normal projective birational models $W$ of $P$ over $K$, as in \cite[Definition 1.3]{CEKZ}. Over a curve, for smooth $X$, this minimum equals $\kk(P,K_P)$ (Lemma~\ref{arith:lem:regular-invariant}). We use the section-growth definition of $\kappa_\sigma$.

For a base curve of positive genus we study the case in which the arithmetic fibre has a regular model with nef and big canonical class. Our main question concerns equality over an elliptic curve. Which pluricanonical sections of the fibre can one recover from global sections after a single finite cover of the base? The answer involves two graded algebras. The first comes from the slope-zero subbundles of the pluricanonical direct images. The second records all sections of the pullback of $K_X$ on the normalization of the base change. A genus-two example in Section~\ref{arith:subsec:genus-two-example} shows that the second algebra can be strictly larger even when $K_X$ is relatively ample.

\begin{theorem}[Arithmetic subadditivity and canonical algebra rigidity]\label{arith:main:big}
Let $k$ be algebraically closed of characteristic $p>0$ and let $f:X\to B$ be a fibration of smooth projective integral $k$-varieties with $B$ a curve of genus $g\geq1$. Put $P=X_\eta$ and $r=\dim P>0$. Assume that $P$ has a regular projective birational model $P_0$ over $k(B)$ with $K_{P_0}$ nef and big. Then
\[
 \kk(X)=\kappa_\sigma(X,K_X)\geq\kk(B)+\kb(P).
\]
If $g\geq2$, then $\kk(X)=r+1$. If $B$ is elliptic, either $\kk(X)=r+1$, or $\kk(X)=r$ and the following hold.
\begin{enumerate}
\item There is a multiplication isogeny $\beta:B'\to B$ such that $X'=X\times_B B'$ is integral and birational over $B'$ to a product with a projective integral $k$-variety.
\item Let $\pi:X'\to X$ be the projection. For $j>0$, write $U_j\subseteq f_*\OO_X(jK_X)$ for the Harder--Narasimhan truncation of slopes at least zero, and set $U_0=\OO_B$. In this case each nonzero $U_j$ is semistable of degree zero. For the same isogeny, the graded algebra $\bigoplus_j\beta^*U_j$ is the constant algebra $A\otimes_k\OO_{B'}$, where $A=\bigoplus_j H^0(X',j\pi^*K_X)$. Let $\widehat X=\operatorname{Norm}(X')$, $\widehat f:\widehat X\to B'$, and $\widehat D$ be the pullback of $K_X$. Then
\[
 \bigoplus_{j\geq0}\widehat f_*\OO_{\widehat X}(j\widehat D)
 \simeq A^\dagger\otimes_k\OO_{B'},\qquad
 A^\dagger=\overline A^{\operatorname{Frac}(A)}.
\]
There is a common nonzero homogeneous $c_0\in A$ with $c_0 A^\dagger\subseteq A$. Writing $Q_\beta=\deg_{\mathrm{insep}}\beta$, every element of $A^\dagger$ has its $Q_\beta$-th power in $A$. More precisely, there are graded inclusions
\[
 A\otimes_k\OO_{B'}\ \subseteq\ \bigoplus_{j\geq0}\beta^* f_*\OO_X(jK_X)\ \subseteq\ A^\dagger\otimes_k\OO_{B'},
\]
and every local section of the last algebra has its $Q_\beta$-th power in the first.
\item Semiampleness of $K_{P_0}$, finite generation of $A$, of $A^\dagger$, of the absolute canonical ring of $X$, and of the relative canonical algebra of $f$ are equivalent. When they hold, the relative canonical model $W\to B$ satisfies
\[
 \operatorname{Norm}(W\times_B B')\simeq (\operatorname{Proj}_k A^\dagger)\times_k B'.
\]
\item If $K_X$ is $f$-nef and $K_{P_0}$ is semiample, then $K_X$ is semiample.
\end{enumerate}
\end{theorem}
The model $P_0$ is defined over the original field $k(B)$. When $K_P$ is nef and big one can take $P_0=P$. Parts (1)--(3) allow $K_X$ to have negative degree on curves contracted by $f$. The divisor $\widehat D$ in (2) can differ from $K_{\widehat X}$ under an inseparable base change. Part (2) describes the discrepancy between the two section algebras even when their finite generation is unknown. Under the conditions of (3), Theorem~\ref{arith:thm:finite-gen} gives finite birational universal homeomorphisms between the corresponding models.

\begin{corollary}[Threefolds with arithmetic general-type fibres]\label{arith:main:three-big}
Let $f:X\to B$ be a fibration from a smooth projective threefold to a smooth projective curve of positive genus in arbitrary positive characteristic. Put $P=X_\eta$ and suppose $\kappa_{\mathrm{bir}}(P)=2$. Then
\[
 \kappa(X)=\kappa_\sigma(X,K_X)\geq \kappa(B)+2.
\]
If $B$ is elliptic and $\kappa(X)=2$, the absolute and relative canonical algebras are finitely generated, and the normalized relative canonical model is a product after a multiplication isogeny as in Theorem~\ref{arith:main:big}. If in addition $K_X$ is $f$-nef, it is semiample. No geometric normality of $P$ is required.
\end{corollary}

\subsection{Relation to earlier results}
For a smooth surface over a curve, Chen and Zhang \cite[Theorem 1.3]{ChenZhang15} use the dualizing sheaf of the geometric generic fibre before normalization. By flat field extension its section dimensions agree with those of the arithmetic fibre. In dimension three and characteristic $p>5$, Birkar, Chen and Zhang \cite[Theorem 1.2 and Corollary 1.3]{BCZ18} treated fibrations over $\overline{\mathbb F}_p$ under geometric hypotheses, and Ejiri and Zhang \cite{EZ} proved subadditivity for smooth geometric generic fibres over arbitrary algebraically closed fields. Zhang \cite[Theorem 1.2]{Zhang17} established the arithmetic inequality for threefolds over curves in the relatively big case, allowing klt pairs. His subsequent result \cite[Theorem 1.4]{ZhangJEMS} covers smooth threefolds over positive-genus curves with zero boundary in every relative Kodaira dimension for $p>5$. In Corollary~\ref{arith:main:three-big} the additional characteristics for the inequality are $2$, $3$ and $5$.

For general-type bases, Patakfalvi \cite{PatakfalviBase} proved subadditivity under a non-nilpotence condition on the Hasse--Witt matrix of the geometric general fibre. The counterexamples of Cascini, Ejiri, Koll\'ar and Zhang \cite[Section 1.2]{CEKZ} have uniruled bases. The distinction between a regular arithmetic fibre and a singular fibre product is also relevant to the numerical counterexample in \cite[Example 4.5]{EjiriNum}. A fibre product of regular curves over an imperfect field can fail to be regular. In the example of Section~\ref{arith:subsec:genus-two-example}, two copies of $u^2=x^5+t$ give, after eliminating $t$ from the difference of the two equations, the relation
\[
 (u_1-u_2)^2=x_1^5-x_2^5.
\]
Indeed, the prime $(x_1,x_2,u_1-u_2)$ lies over the point $x_1=0$ of the first regular curve. Adjoining $x_2$ and $u_1-u_2$ to its local DVR and localizing at this prime gives a regular local ambient ring of dimension three. The displayed relation lies in the square of its maximal ideal. The quotient thus has embedding dimension three and dimension two, so Theorem~\ref{arith:thm:fixed-arithmetic} cannot be applied directly to this product.

Zhang's proof \cite[Corollary 2.12]{Zhang17} uses a nef subsystem after Frobenius pullback. His work \cite{ZhangSubadd} also relates positivity of direct images to Frobenius trace. In \cite[Proposition 7.1 and Corollaries 7.2--7.3]{Zhang19v3}, relative ampleness, strong $F$-regularity and finiteness of the automorphism scheme of a general fibre, together with degree zero of the direct images in sufficiently divisible degrees, yield isotriviality and a birational product after finite base change. Our starting point over an elliptic curve is the equality $\kk(X)=\dim P$. We work with the slope-zero subalgebra on the original base, allowing the remaining Harder--Narasimhan slopes to be negative.

Semipositivity for sharply $F$-pure families and weak positivity under geometric stable-section hypotheses were developed in \cite{Patakfalvi14,Ejiri17}. Ejiri's absolute results \cite[Corollary 6.5 and Theorem 7.3]{Ejiri24} are particularly close to our argument. The latter theorem assumes finite generation of the arithmetic generic log canonical ring and equality of stable and ordinary sections in sufficiently large divisible degrees. Its elliptic case already uses torsion of degree-zero characters. We apply Corollary 6.5 to auxiliary pairs with a small ample boundary. This leaves a fixed divisor of imposed vanishing on the arithmetic fibre and removes the need for either of those assumptions on the original canonical ring. For numerical dimension, compare \cite[Theorem 4.1]{EjiriNum}, which assumes $F$-purity on the geometric generic fibre and includes a contribution from the base. Corollary~\ref{cor:numerical} below gives a fibre bound for bases of maximal Albanese dimension using regularity over the original function field.

For threefolds in characteristic $p>3$, the absolute finite-generation and semiampleness conclusions of Corollary~\ref{arith:main:three-big} follow from Xu \cite{Xu24}. See also \cite{Xu26} for numerical dimension two and \cite{BWX} for abundance in characteristic $p>42$. The corresponding applications here include $p=2,3$. We use the existing minimal model and abundance theorems for surfaces over imperfect fields \cite[Theorems 1.4--1.5]{BCZ18}, \cite{TanakaMMP,TanakaImperfect331}.

\subsection{Proof strategy}
Theorem~\ref{arith:thm:fixed-cost} gives a fixed ample divisor $J$ on a base $Y$ of maximal Albanese dimension and a fixed effective Cartier divisor $R'$ on the regular nef and big arithmetic model. For every sufficiently large $m$ and every sufficiently large $q=p^e$ depending on $m$, the generic image of a morphism
\[
 \big((F_Y^e)_*\OO_Y(-J)\big)^{\oplus l_{m,q}}\longrightarrow f_*\OO_X(mK_X)
\]
contains $H^0(P,mK_P-R')$ with its natural inclusion. This system is birational and has codimension $O(m^{r-1})$. Over a curve of genus $g$, its image lies in the Harder--Narasimhan truncation of slopes at least $g-1$. Over an elliptic curve in the nonbig case, a nontorsion character would either produce a rational ruling of the arithmetic function field or contradict the trace comparison. Trivializing two consecutive degrees then suffices for all degrees by Lemma~\ref{arith:lem:propagation}.

The fixed divisor gives the uniform inclusion \eqref{arith:eq:multiplier-generic}. Combined with the conductor of the generic normalization, it supplies a common multiplier for every power of every normalized section. We first recover the normalized algebra by almost-integral closure. The inseparable degree of the isogeny then bounds the Frobenius power needed for descent and identifies this closure with ordinary integral closure.

Sections~\ref{arith:sec:rigidity} and~\ref{arith:sec:algebra} prove Theorem~\ref{arith:main:big}. Section~\ref{arith:sec:threefolds} treats threefolds. Section~\ref{arith:subsec:genus-two-example} computes the two algebras and their conductor for a family in characteristic two. Appendix~\ref{arith:sec:appendix-model} separates the \'etale and purely inseparable stages of the model comparison.

\section{Reflexive divisors, finite covers and Iitaka fields}\label{sec:fields}
For a normal variety, $\OO_V(D)$ is the rank-one reflexive sheaf of a Weil divisor $D$. If $\pi:W\to V$ is finite dominant between normal varieties, define the pullback of a Weil divisor by the ramification indices of discrete valuations in codimension one. This agrees with Cartier pullback when $D$ is Cartier. Write $I(D)$ for the subfield of the function field generated over the ground field by ratios of sections of $\OO_V(mD)$ of the same degree $m>0$, whenever $\kk(V,D)\geq0$. Then $\kk(V,D)=\trdeg_K I(D)$ over any ground field $K$.
\begin{lemma}[Finite descent of section fields]\label{lem:finite}
For a finite dominant morphism $\pi:W\to V$ of normal projective integral varieties over a field $K$ and a Weil divisor $D$ on $V$, $\kk(W,\pi^*D)=\kk(V,D)$. In the nonnegative case $I(\pi^*D)$ is algebraic over $I(D)$. The same assertions hold for rational Weil divisors by clearing denominators. For the dimension assertion with Cartier divisors, see also the covering theorem in \cite[Theorem 2.3 in arXiv:1705.00847v3]{ZhangJEMS}.
\end{lemma}
\begin{proof}
Write $d=[K(W):K(V)]$. A section upstairs is a rational function $a$ satisfying $v_Q(a)+m e(Q/P)\operatorname{coeff}_P D\geq0$ at every prime $Q$ over $P$. Over an algebraic closure of the fraction field of the DVR at $P$, the roots of the characteristic polynomial of multiplication by $a$, counted with multiplicities, have valuations at least $-m\operatorname{coeff}_P D$. Its $i$th coefficient is therefore a section of $\OO_V(imD)$. In particular the norm of a nonzero section gives a nonzero section downstairs of degree $dm$. This argument includes purely inseparable extensions.

Choose a nonzero section $t$ downstairs of some degree $b$. For any two nonzero sections $a,a'$ upstairs of degree $m$, the characteristic coefficients of $a^b/\pi^*t^m$ belong to $I(D)$: the $i$th coefficient is a section of degree $ibm$ divided by $t^{im}$. Thus this ratio, and similarly the ratio involving $a'$, is algebraic over $I(D)$. It follows that $(a/a')^b$ and hence $a/a'$ are algebraic over $I(D)$. The opposite field inclusion follows by pullback. This proves both assertions.
\end{proof}
\section{Arithmetic generic fibres and preliminary comparisons}\label{arith:sec:prelim}
We write $\kk(V)=\kk(V,K_V)$ for smooth $V$. For a rational Cartier divisor $D$ on a normal projective variety $V$ we use the section-growth convention of \cite{EjiriNum}. The number $\kappa_\sigma(V,D)$ is the largest integer $j\geq0$ such that for some ample Cartier divisor $A$ the limsup of $h^0(V,mD+A)/m^j$ in sufficiently divisible degrees is positive. We set it equal to $-\infty$ if there is no such $j$. Bounded residue twists can be absorbed into a fixed larger ample divisor, so passing to a positive multiple does not change the invariant. We use $\kk(V,D)\leq\kappa_\sigma(V,D)\leq\dim V$ and the equivalence of top section-growth dimension with bigness.

For a smooth base and smooth total space the arithmetic fibre $P$ is regular by localization. For a normal total space in the auxiliary arguments below, regularity of the arithmetic fibre is assumed explicitly. Generic adjunction identifies the restriction of $K_X$ with $K_P$ up to the constant base canonical line: on the smooth locus of $X$ the graph of $f$ is a regular immersion into $X\times_kY$, followed by a smooth projection to $Y$. The relative dualizing line is $\omega_X\otimes f^*\omega_Y^{-1}$ and restricts by flat base change at the generic point to $\omega_{P/K}$. This does not require separability. If $Y=B$ is a curve, its function field has $p$-rank one. A nonseparable extension $k(X)/k(B)$ would make a $p$-basis element a $p$th power in $k(X)$, contrary to the relative algebraic closedness of $k(B)$. Hence a fibration over a curve is separable and its generic fibre geometrically integral (cf. \cite[Proposition 2.1 in arXiv:1705.00847v3]{ZhangJEMS}). It is flat over the curve by torsion-freeness over each base DVR.

\begin{lemma}[Arithmetic regular-model invariance and geometric comparison]\label{arith:lem:regular-invariant}
Let $X\to B$ be a fibration from a smooth projective variety over the algebraically closed field $k$ onto a smooth projective curve. Let $K=k(B)$ and $P=X_\eta$. Then $P$ is regular and geometrically integral, and $\kb(P)=\kk(P,K_P)$. If $S$ is a smooth projective birational model over $\overline K$ of the normalized geometric generic fibre, then
\[
 \kb(P)\geq\kk(S).
\]
The assertion about $S$ assumes such a smooth model exists; this holds in relative dimension two. In particular, for threefolds over curves the strong inequality implies the geometric one.
\end{lemma}
\begin{proof}
The preceding observations give regularity and geometric integrality. To justify the birational invariant over the imperfect field, take any normal projective birational model $P_1$ of $P$ over $K$, and spread it to a normal projective model over an open of $B$. Every individual section of $mK_P$ extends to a relative pluricanonical section of $X$ over a smaller nonempty open by properness and coherence of the direct image. Trivialize the base canonical line on that open; the extension is now an absolute pluricanonical form on the smooth ground-field total space there. At each codimension-one point of the spread of $P_1$ dominating the base, the rational map to that total space extends by properness over the base. Its pullback of absolute pluriforms is regular there, since the spread is normal and hence smooth over the perfect field at those points, and the birational map is separable. Divide by the same base canonical trivialization and restrict to $P_1$. This yields an injection of canonical section spaces, with compatible rational identifications, for every $m$. Thus $\kk(P,K_P)\leq\kk(P_1,K_{P_1})$, and taking the minimum over models gives the first equality. No resolution over $K$ is required.

For the geometric comparison let $V=P\times_K\overline K$ and $\nu:V^\nu\to V$ be normalization. Flat field extension of the Gorenstein curve or higher-dimensional regular scheme $P$ commutes with the invertible relative dualizing line, so $\omega_V$ is the scalar extension of $\omega_P$. The raw $V$ is integral and Gorenstein. Finite normalization duality in codimension one gives an effective conductor Weil divisor $C$ on $V^\nu$ with
\[
 \nu^*K_V\sim K_{V^\nu}+C.
\]
This follows by identifying the conductor with $\mathcal Hom_V(\nu_*\OO_{V^\nu},\OO_V)$ inside the function field and tensoring by the invertible dualizing line; compare Tanaka's canonical-divisor comparison under purely inseparable base changes \cite{TanakaInsep}. To compute the Iitaka dimension of the pullback, descend the finite normalization morphism to a finite extension $K_1/K$, by finite presentation. Thus there is a projective $K_1$-scheme $W$ and a finite morphism $W\to P_{K_1}$ whose base change to $\overline K$ is $\nu:V^\nu\to V$. Since $W_{\overline K}$ is normal and integral, $W$ is normal and integral. The composite $\pi_1:W\to P$ is finite surjective between normal varieties over $K$. Cohomology base change and Lemma~\ref{lem:finite} now give
\[
 \kk(V^\nu,\nu^*K_V)=\kk(W,\pi_1^*K_P)=\kk(P,K_P).
\]
Here $W$ may be viewed over either $K_1$ or $K$, since these fields differ by a finite extension. In particular the finite-descent lemma is applied to the original normal $P$, not to the possibly nonnormal $V$. Over the algebraically closed field $\overline K$, the pullback of regular pluricanonical forms from a smooth projective birational model to the normal $V^\nu$ is regular at every codimension-one point by the properness argument above. Multiplication by the effective conductor gives the dimension inequality. This proves the strong-to-weak implication on the original arithmetic fibre, as also discussed in \cite[Section 1]{ZhangJEMS}.
\end{proof}

\subsection{A normal compactification preserving the canonical algebra}
The existence of a regular generic model need not provide a smooth projective total-space model in high dimension. The following construction preserves the ordinary canonical direct images while allowing singularities over finitely many closed points of the base.

\begin{lemma}[Extraction over closed points]\label{lem:extract}
Let $X$ and $V_0$ be normal projective integral varieties birational over a smooth projective curve $B$, both dominating $B$. There is a projective birational morphism $V\to V_0$ with $V$ normal, an isomorphism over the generic point of $B$, such that every vertical prime divisor of $X$ has a codimension-one centre on $V$.
\end{lemma}
\begin{proof}
We modify $V_0$ vertically to obtain a model on which every vertical prime divisor of $X$ is visible. Only finitely many such valuations are not already visible: choose dense opens of $X$ and $V_0$ on which the birational map is an isomorphism; the complement in $X$ has only finitely many codimension-one components. Here is an explicit extraction of one of the remaining valuations $v=\operatorname{ord}_F$, where $F$ is a prime of $X$ over a closed point $b\in B$. Its centre on the current projective model exists by properness. Choose an affine open $U$ containing the centre, over an open of $B$ where $b$ is defined by a uniformizer $t$. Choose elements $z_1,\ldots,z_{d-1}$ of value zero in $k(X)$ with residues algebraically independent over $k$, where $d=\dim X$. Such elements exist because the residue field of the divisorial valuation has transcendence degree $d-1$. On $U$ write them as $z_i=a_i/c$ for regular functions $a_i,c$ with $c\ne0$, using a common denominator. Then $v(a_i)=v(c)\geq0$. Choose $N$ with $Nv(t)>v(c)$, and blow up the ideal
\[
 (c,a_1,\ldots,a_{d-1},t^N).
\]
This ideal is the unit ideal off the fibre on $U$. Let $g$ be the current map to $B$. Take the ideal of the scheme-theoretic closure of the subscheme defined on $U$ and add the ideal $g^*\OO_B(-Nb)$. The restriction to $U$ is unchanged, and the global ideal is the unit ideal away from $b$. In the blowup chart with denominator $c$, the centre of $v$ lies in the chart since the ratios $a_i/c$ and $t^N/c$ have nonnegative value. The residue field of the centre embeds into the residue field of the valuation and contains the residues of the $z_i$. Normalize the blowup in the common function field. The valuative criterion again gives a centre, lying over the one on the chosen chart, with residue transcendence degree at least $d-1$. Since the centre lies over $b$ (as $v(t)>0$), it cannot be the generic point. The dimension formula for an integral finite-type $k$-scheme now makes the centre a height-one point. The corresponding local DVR, dominated by the valuation ring of $v$ in the same fraction field, equals that valuation ring. This extracts $v$ as a prime divisor. All these operations are projective, and are isomorphisms over the generic point of $B$.

Each subsequent blowup is an isomorphism near every previously extracted codimension-one point. Indeed, the new ideal is nonzero and principal in the corresponding DVR, hence invertible in a neighbourhood. Normalization leaves this normal open unchanged. Repeating the construction for the finite list proves the lemma.
\end{proof}

\begin{proposition}[Preservation of the canonical algebra]\label{arith:prop:visible-model}
Let $f:X\to B$ be a fibration with $X$ smooth projective and $B$ a smooth projective curve. Let $P_0$ be a regular projective $k(B)$-variety birational to $P=X_\eta$. There is a normal projective fibration $g:V\to B$ with generic fibre $P_0$, birational to $X$ over $B$, for which
\begin{equation}\label{arith:eq:visible-algebra}
 \bigoplus_{j\geq0}g_*\OO_V(jK_V)
   \simeq \bigoplus_{j\geq0}f_*\OO_X(jK_X).
\end{equation}
Here the left-hand sheaves are divisorial sheaves. The identification is induced by rational absolute pluricanonical forms on the common function field and commutes with multiplication and absolute Frobenius trace. In particular $V$ is smooth over $k$ above a dense open of $B$, but $K_V$ need not be $\Q$-Cartier globally.
\end{proposition}
\begin{proof}
Choose a projective embedding of $P_0$ over $k(B)$, take its closure in a projective space over $B$, and normalize the reduced scheme-theoretic closure. This gives a normal projective integral model $V_0\to B$ with generic fibre $P_0$ because $P_0$ is normal. The algebraic constants of $k(B)$ in the total function field are unchanged; Stein factorization and normality of $B$ give the fibration condition. Its regular locus contains the generic fibre, by localization. The image of the closed nonregular locus in $B$ is closed by properness and misses the generic point. Consequently the model is regular, hence smooth over the perfect ground field $k$, over a dense open of $B$.

Apply Lemma~\ref{lem:extract} to $X$ and $V_0$. The resulting $g:V\to B$ still has generic fibre $P_0$ and satisfies $g_*\OO_V=\OO_B$ by Stein factorization.

We compare sections over any open of $B$. A rational absolute pluricanonical form regular on $X$ there is regular on $V$ at each prime: the rational map $V\dashrightarrow X$ over $B$ extends over the DVR by properness and then on a neighbourhood of the height-one point by finite presentation. The source is smooth over the perfect field $k$ near that point and $X$ is smooth over $k$, so pullback of a regular absolute top form, and of its tensor powers, is regular. 

Conversely, a reflexive pluricanonical form on $V$ is regular at the vertical primes of $X$ by their visibility: both height-one local rings are the same DVR inside the common function field. Their lattices of absolute top differentials over $k$, and hence of every tensor power, coincide. This is a comparison of the canonical lattices, not just of the orders of rational functions in an unspecified choice of canonical divisor. At a horizontal prime of $X$, use the rational map to $V$ over a dense open of $B$ on which $V$ is smooth over $k$. It extends over the DVR by properness of the model and on a neighbourhood by finite presentation. Its image belongs to the regular locus of $V$ since the prime dominates $B$ and $P_0$ is regular. This locus is smooth over $k$, although the morphism to $B$ need not be smooth there. Again the pullback of the absolute pluriform is regular. On normal varieties divisorial sections are characterized by precisely these codimension-one tests. This proves the equality of sheaves and of their multiplication. 

The absolute trace on divisorial canonical powers of a normal model is obtained on its regular locus and extended reflexively across codimension at least two. The trace on rational canonical forms, with the associated projection formula for powers, agrees on the common dense smooth open of the two models, hence on the rational section spaces. Thus the direct-image trace maps agree under \eqref{arith:eq:visible-algebra}. This argument uses regularity of the two arithmetic models, not geometric regularity of either, and no resolution of $V$. In particular, restricting \eqref{arith:eq:visible-algebra} to the generic point and using the same base canonical trivialization identifies the entire graded canonical rings of $P$ and $P_0$, not only their Iitaka dimensions.
\end{proof}

\subsection{Absolute canonical trace and fixed vanishing}
On the regular locus of a normal variety $X$ over $k$, the absolute Frobenius $F_X$ is finite flat and its canonical trace $(F_X)_*\omega_X\to\omega_X$ is surjective. Indeed the inclusion of the structure sheaf into its Frobenius pushforward splits locally, and finite duality gives the trace. Restricting to the arithmetic generic fibre is localization over the base. In particular the localized map remains surjective, with coherent kernel, even when the arithmetic fibre is not geometrically smooth. On the regular locus, the projection formula gives the trace from $(F_X^e)_*\OO_X(K_X+qL)$ to $\OO_X(K_X+L)$, where $q=p^e$. For an integral Weil divisor $L$ this map extends to the corresponding divisorial sheaves on the normal variety: both are the extensions from the regular locus (Frobenius is finite and preserves the open and its complement). We only use surjectivity near the regular arithmetic generic fibre. Pushing to the base uses $fF_X^e=F_Y^ef$, so that the source is a Frobenius \emph{pushforward} of the direct image. In the rest of the paper $D=K_X$, $D_P=D|_P$, and $\mathcal E_m=f_*\OO_X(mD)$.

\begin{lemma}[Uniform absolute trace with imposed vanishing]\label{arith:lem:absolute-trace}
Let $f:X\to Y$ be a fibration of projective varieties over $k$ with $X$ normal, $Y$ smooth and $P=X_\eta$ regular. Put $K=k(Y)$ and $D_P=K_X|_P$. Suppose $D_P$ is nef and big and $R$ is an effective Cartier divisor on $P$. There exist an effective Cartier divisor $R'\geq R$ and an integer $m_0$ such that for $m\geq m_0$ and $q=p^e$, $e\geq1$, the absolute trace induced from $X$ maps
\[
 (F_{\Spec K}^e)_*H^0(P,(1+(m-1)q)D_P-qR')
 \quad\text{onto}\quad H^0(P,mD_P-R').
\]
Here the target and source are viewed via their natural inclusions in the corresponding canonical spaces; the map with imposed vanishing is the restriction of the canonical trace. The complete line bundle $\OO_P(mD_P-R')$ is very ample for all sufficiently large $m$.
\end{lemma}
\begin{proof}
On the regular locus of $X$ the absolute trace $F_{X*}\omega_X\to\omega_X$ is surjective: that locus is smooth over the perfect field $k$, Frobenius is finite flat and the inclusion of the structure sheaf splits locally. The arithmetic generic fibre is contained in that locus by regularity of $P$ and localization. The trace extends as a map of divisorial sheaves on the normal total space, and localization over the generic point of $Y$ commutes with it, since Frobenius takes inverse images of open subsets to the same underlying subsets. It gives a surjective $\OO_P$-linear map $F_{P*}\OO_P(D_P)\to\OO_P(D_P)$ with coherent kernel $\mathcal J$. This is the localized trace on the absolute canonical line, not the relative Frobenius trace of the potentially singular geometric generic fibre.

Choose a very ample Cartier divisor $H$ on $P$ sufficiently positive that Fujita vanishing \cite{KeelerFilters} gives $H^1(P,\mathcal J(aH+N))=0$ for every integer $a\geq1$ and every nef Cartier $N$. We can also require $H+N$ to be very ample for every nef Cartier $N$: for a fixed very ample $H_0$, Fujita vanishing applied to $\OO_P$ makes $cH_0+N'$ globally generated for a fixed sufficiently large integer $c$ and all nef $N'$ (by Castelnuovo--Mumford regularity); tensor with one more $H_0$. Here the integer multiple and the variable nef divisor are independent. Fujita vanishing is valid over the field $K$ (it also follows by extension to an algebraic closure and flat base change). By bigness, choose $m_1$ with $m_1D_P-H-R$ linearly equivalent to an effective divisor $E$, and set $R'=R+E$. Put $J_m=(m-1)D_P-R'$. For $m\geq m_1+1$, every $p^jJ_m$ is linearly equivalent to $p^jH+p^j(m-1-m_1)D_P$. Consequently the trace kernel twisted by $p^jJ_m$ has vanishing first cohomology for every $j\geq0$. The projection formula and iteration give the surjection on global sections of the localized trace
\[
 (F_{\Spec K}^e)_*H^0(P,D_P+qJ_m)\twoheadrightarrow H^0(P,D_P+J_m).
\]
The projection formula with the canonical section of $R'$ identifies this map with the restriction stated in the lemma. The source is a restriction of scalars along $F_{\Spec K}^e$: the trace $T_e$ satisfies $T_e(a^q s)=aT_e(s)$ for $a\in K$. Since $K$ need not be perfect, this must not be interpreted using arbitrary $q$th roots in $K$. It is not a relative trace over $K$.

Finally $mD_P-R'\sim H+(m-m_1)D_P$ is very ample by the choice of $H$ and nefness of $D_P$. Its complete section space therefore recovers $K(P)$ over $K$ even before passing to a geometric fibre.
\end{proof}

\section{Uniform absolute generation and birational canonical subsystems}\label{arith:sec:generation}
We use the absolute adjoint generation theorem of Ejiri \cite[Example 5.8 and Corollary 6.5(2)]{Ejiri24}. Two base divisors enter the argument. The first comes from the Albanese variety and may have degree zero on contracted curves. Its role is to give a bound independent of the adjoint degree. The second is very ample and gives a uniform twist for Frobenius pushforwards.

\begin{theorem}[Uniform arithmetic adjoint generation]\label{arith:thm:fixed-arithmetic}
Let $f:X\to Y$ be a fibration with $X$ normal projective, $Y$ smooth projective of maximal Albanese dimension, and $P=X_\eta$ regular, over an algebraically closed field of characteristic $p>0$. Suppose the canonical line of $P$ is nef. Put $D=K_X$, $n=\dim Y$. Fix a very ample divisor $H_*$ on $X$. For every sufficiently large multiple $H$ of $H_*$ there is an ample Cartier divisor $J_0$ on $Y$ such that
\[
 f_*\OO_X(mD+H)\otimes\OO_Y(J_0)
\]
is generically globally generated for every integer $m\geq1$. Here all canonical sheaves on $X$ are divisorial.

The morphism $f$ need not be separable or equidimensional. If $Y=B$ is a curve of genus $\gamma\geq1$, the same choice of $H$ gives the stronger uniform estimate
\begin{equation}\label{arith:eq:fixed-slope}
 \mu_{\min}\bigl(f_*\OO_X(mK_X+H)\bigr)\geq\gamma-1\qquad(m\geq1).
\end{equation}
The twist $H$ is fixed as $m$ varies.
\end{theorem}
\begin{proof}
Generation over a point is automatic, so assume $n>0$. Since $P$ is regular, properness and openness of the regular locus give a dense open $Y_0$ of $Y$ over which $X$ is smooth over $k$. On the normal total space we use divisorial sheaves and their multiplication maps. In the terminology of \cite[Section 2]{Ejiri24}, the Weil divisors used here are almost Cartier: they are Cartier at every codimension-one point and are extended as reflexive sheaves. Write $K=k(Y)$ and $D_P=D|_P$. By generic adjunction $D_P$ represents $K_P$ up to a constant line, also for an inseparable fibration, using relative dualizing lines rather than a wedge of relative differentials. The absolute trace on this smooth open localizes to a surjection $F_{P*}\OO_P(D_P)\to\OO_P(D_P)$ with coherent kernel $\mathcal K$ (cf. Lemma~\ref{arith:lem:absolute-trace}). Absolute Frobenius on $P$ is finite, since $K$ is $F$-finite. For $H$ a sufficiently large multiple of $H_*$, Bertini gives a member smooth on the regular locus of $X$. We use this member as $H$. Increasing the lower bound on the multiple if necessary, Fujita vanishing gives
\[
 H^1(P,\mathcal K\otimes\OO_P(p^j((m-1)D_P+H_P)))=0
 \quad(j\geq0,\ m\geq1).
\]
Here $D_P$ is nef, and $p^jH_P$ is a positive multiple of a fixed sufficiently ample divisor. We also take $H$ large enough that $\OO_P(K_P+H_P+N)$ is globally generated for every nef Cartier divisor $N$ on $P$, by Fujita vanishing and Castelnuovo--Mumford regularity. This ensures positive rank in \eqref{arith:eq:fixed-slope}. This vanishing follows over $K$ by extension to an algebraic closure, and does not require $P$ to be geometrically reduced. Iteration and projection formula give surjectivity on generic sections of the absolute trace
\begin{equation}\label{arith:eq:twisted-absolute}
 (F_Y^e)_*f_*\OO_X((1+(m-1)q)D+qH)\longrightarrow
 f_*\OO_X(mD+H),\qquad q=p^e,
\end{equation}
for every $m\geq1$ and every $e$.

Let $a_Y:Y\to\operatorname{Alb}(Y)$ be an Albanese morphism and put $H_Y=a_Y^*L$ for a symmetric globally generated ample divisor $L$. Since $a_Y$ is generically finite onto its image, $H_Y$ is big and globally generated. The generic point lies over the open set where $a_Y$ is finite. By \cite[Example 5.8]{Ejiri24}, $(\{\eta\},H_Y)$ satisfies condition $(*)_0$. Set $J=(n+1)H_Y$.

Fix $m\geq2$ and choose $i>m$ prime to $p$. Apply \cite[Corollary 6.5(2)]{Ejiri24} with $W=Y$, $S=\{\eta\}$ and $\Delta=H/i$. We spell out the distinction between its global and open hypotheses. The normal integral scheme $X$ is equidimensional and satisfies $S_2$ and $G_1$, and $i\Delta$ is Cartier. On $X_0=f^{-1}(Y_0)$ the pair $(X_0,\Delta|_{X_0})$ is $F$-pure since $X_0$ and the divisor $H|_{X_0}$ are smooth over $k$ and the coefficient is less than one. The divisor $iK_{X_0}+H|_{X_0}$ is Cartier. It is relatively ample after shrinking $Y_0$, since its restriction to $P$ is ample. The Cartier index condition thus holds on $X_0$, even if $K_X$ is not $\Q$-Cartier on $X$.

For this auxiliary pair the finite-generation and stable-section hypotheses in the proof of \cite[Corollary 6.5]{Ejiri24} follow from relative ampleness, relative Serre vanishing and \cite[Lemma 3.6]{Ejiri24}. In particular the finitely many residue-degree modules of the rounded adjoint ring are section modules of coherent twists of $iK_{X_0}+H|_{X_0}$. Taking the parameters $a=0$, $l=n+1$ and the adjoint degree $it$ gives
\begin{equation}\label{arith:eq:small-boundary}
 \mathcal G_{i,t}(J)\text{ is generically globally generated},\qquad
 \mathcal G_{i,t}=f_*\OO_X(itD+tH),
\end{equation}
for all sufficiently large $t$ (the threshold may depend on $i$). The twist $J$ is independent of $i$ and $t$.

For each $q=p^e$, write
\[
 N_q=1+(m-1)q=it+j,\qquad 0\leq j<i.
\]
Then $t\to\infty$ and $q-t\to\infty$ with $q$, since $0<(m-1)/i<1$. The fixed finite set of residual indices $j$ causes no unbounded base cost. In fact for all sufficiently large $v$, the $K$-span of the restrictions of $H^0(X,jD+vH)$ is the entire $H^0(P,jD_P+vH_P)$. To see this, regard $P$ as the closed fibre over the $K$-rational generic point of $Y_K$, hence a closed subscheme of $X_K$. Apply Serre vanishing on $X_K$ to the coherent kernel of the restriction of the base-changed divisorial sheaf $\OO_X(jD)$ to $P$, tensored by $vH$; the restriction is the canonical line power since $P$ lies in the regular open. Then use flat field base change for $H^0(X,jD+vH)$. The threshold can be taken uniformly over $0\leq j<i$.

The two-factor multiplication
\begin{multline*}
 H^0(P,itD_P+tH_P)\otimes_K H^0(P,jD_P+(q-t)H_P)\\
 \longrightarrow H^0(P,N_qD_P+qH_P)
\end{multline*}
is surjective for $q$ large. Indeed on the projective scheme $P\times_K P$ apply Fujita vanishing to the ideal of its diagonal and to the exterior product of the two line bundles. Both ample exponents tend to infinity and both canonical exponents are nonnegative; subtracting a fixed sufficiently large multiple of $H_P\boxtimes H_P$ leaves a nef twist. This argument works even if the product is nonreduced. Restriction to the diagonal and the K\"unneth formula give the multiplication assertion.

Multiply $\mathcal G_{i,t}$ by a finite collection of the global residual sections of $jD+(q-t)H$ chosen above. The resulting map from a finite direct sum of copies of $\mathcal G_{i,t}$ to $f_*\OO_X(N_qD+qH)$ is generically surjective. Together with \eqref{arith:eq:small-boundary}, finite Frobenius pushforward and \eqref{arith:eq:twisted-absolute}, we obtain, for each sufficiently large $q$, a generically surjective map
\begin{equation}\label{arith:eq:frob-cover}
 \bigl((F_Y^e)_*\OO_Y(-J)\bigr)^{\oplus l_q}
 \longrightarrow f_*\OO_X(mD+H).
\end{equation}
For $m=1$ the same presentation follows directly: for $q$ large the restrictions of global sections of $D+qH$ span the arithmetic generic section space, by the same Serre vanishing argument on $X_K$. Pushing the resulting map from a trivial bundle through $F_Y^e$ and composing with \eqref{arith:eq:twisted-absolute} gives \eqref{arith:eq:frob-cover} (with $J=0$, or with the same fixed $J$ after multiplication by a nonzero section of $J$). Thus $H$ and $J$ are fixed before $m$ is chosen. For each $m$ the presentation holds for every $e\geq e_0(m)$, with the dependence on $i=i(m)$ absorbed in $e_0(m)$.

Fix any very ample divisor $G$ on $Y$. For sufficiently large $q$, the sheaf $(F_Y^e)_*\OO_Y(-J)((n+1)G)$ is globally generated. In fact its Castelnuovo--Mumford regularity with respect to $G$ follows from
\[
 H^a(Y,\OO_Y(-J+q(n+1-a)G))=0\qquad(1\leq a\leq n),
\]
by Serre vanishing and projection formula. Set $J_0=(n+1)G$, which is ample even if the Albanese morphism contracts curves. The maps \eqref{arith:eq:frob-cover} prove generic generation with this same $J_0$ for every $m$, taking $q$ sufficiently large for that $m$.

For a curve of positive genus, the sheaf $(F_B^e)_*\OO_B(-J)$ is semistable, by Sun's Frobenius direct-image theorem \cite{SunFrob329} and the equal-slope diagonal filtration in genus one. Its slope is $(-\deg J+(q-1)(\gamma-1))/q$, by Riemann--Roch for the degree-$q$ Frobenius. The direct sum of its copies in \eqref{arith:eq:frob-cover} is semistable of that slope. Generic surjectivity to the vector bundle target gives a lower bound for its minimum slope. Take $q$ arbitrarily large (with $m,i$ fixed) to obtain \eqref{arith:eq:fixed-slope}. No uniform threshold in $m$ or $i$ was used.
\end{proof}

\begin{corollary}[Numerical dimension of the arithmetic fibre]\label{cor:numerical}
Under the hypotheses of Theorem~\ref{arith:thm:fixed-arithmetic}, if $K_X$ is $\Q$-Cartier, then
\begin{equation}\label{arith:eq:arith-numerical}
 \kappa_\sigma(X,K_X)\geq\kappa_\sigma(P,K_P)\geq\kk(P,K_P).
\end{equation}
\end{corollary}
\begin{proof}
Let $b>0$ be a Cartier index of $K_X$. If $s=\kappa_\sigma(P,K_P)\geq0$, choose an ample Cartier divisor $A_P$ witnessing growth of order $s$ as in Section~\ref{arith:sec:prelim}. For some $0\leq a<b$ the limsup remains positive along $m=bv+a$. Choose $H$ as in Theorem~\ref{arith:thm:fixed-arithmetic} so large that $H_P-A_P-aK_P$ has a nonzero section. This is possible by ampleness of $H_*|_P$ even if $A_P$ does not extend to $X$. Generic generation in degree $bv$ and multiplication on $P$ give
\[
 h^0(X,bvK_X+H+f^*J_0)
 \ \geq\ h^0(P,bvK_P+H_P)
 \ \geq\ h^0(P,(bv+a)K_P+A_P).
\]
Since $H+f^*J_0$ is fixed and ample, passage to the limsup proves the first inequality. The case $s=-\infty$ is immediate. The second inequality follows from the growth of sections in divisible degrees.
\end{proof}

\begin{theorem}[Uniform Frobenius presentation of a birational subsystem]\label{arith:thm:fixed-cost}
Let $f:X\to Y$ satisfy the hypotheses of Theorem~\ref{arith:thm:fixed-arithmetic} and suppose that the canonical class of $P=X_\eta$ is nef and big. Put $D=K_X$, $D_P=D|_P$, $r=\dim P>0$, and $\mathcal E_m=f_*\OO_X(mD)$. There are an ample Cartier divisor $J$ on $Y$, an effective Cartier divisor $R'$ on $P$, and an integer $m_0$ with the following property. For each $m\geq m_0$ and every sufficiently large $q=p^e$ there is a morphism
\begin{equation}\label{arith:eq:fixed-cost}
 \Phi_{m,q}:\big((F_Y^e)_*\OO_Y(-J)\big)^{\oplus l_{m,q}}\longrightarrow\mathcal E_m
\end{equation}
whose generic image contains the entire subsystem $H^0(P,mD_P-R')$, with its usual inclusion into $H^0(P,mD_P)$. The line bundle $\OO_P(mD_P-R')$ is very ample, and the subsystem has codimension $O(m^{r-1})$. In particular neither $J$ nor $R'$ grows with $m$ or $q$.
\end{theorem}
\begin{proof}
Use the fixed very ample divisor $H$ on $X$ and the fixed ample $J_0$ on $Y$ of Theorem~\ref{arith:thm:fixed-arithmetic}; write $\mathcal G_j=f_*\OO_X(jD+H)$. Thus $\mathcal G_j(J_0)$ is generically generated for every $j\geq1$. The generic adjunction is an identification of dualizing lines and does not require geometric smoothness of $P$. Bigness supplies $l>0$ and a nonzero section of $lD_P-H_P$. Twisting the nonzero coherent sheaf $f_*\OO_X(lD-H)$ by a fixed ample Cartier divisor $J_1$ on $Y$ supplies a global section
\[
 \sigma\in H^0(X,lD-H+f^*J_1)
\]
nonzero on $P$. Let $R$ be its effective divisor on $P$, using a trivialization of the base line there. Multiplication by $\sigma$ gives a morphism $\mathcal G_j(-J_1)\to\mathcal E_{j+l}$ whose generic image is exactly $H^0(P,(j+l)D_P-R)$. Put $J=J_0+J_1$. The generic generation of $\mathcal G_j(J_0)$ gives maps from finite sums of $\OO_Y(-J)$ to $\mathcal G_j(-J_1)$ that are generically surjective.

Apply Lemma~\ref{arith:lem:absolute-trace} to $R$. It gives $R'\geq R$ independent of $m,q$ and a trace surjection with imposed vanishing for all sufficiently large $m$ and every $q$. Moreover $mD_P-R'$ is very ample. The difference of dimensions is at most $h^0(R',\OO_{R'}(mD_P))=O(m^{r-1})$. Indeed, choose a sufficiently ample Cartier class $T$ with $T-D_P$ very ample, and a section of $T-D_P$ not vanishing at any associated point of $R'$; its $m$-th power embeds $\OO_{R'}(mD_P)$ in $\OO_{R'}(mT)$. The Hilbert polynomial for the latter gives the bound, and the claim is immediate if $R'=0$.

Now set $n=1+(m-1)q$ and $j=n-l$. For $q$ sufficiently large, $j\geq2$. Push the preceding maps from sums of $\OO_Y(-J)$ to $\mathcal G_j(-J_1)$ and then to $\mathcal E_n$ by absolute Frobenius. Compose with the absolute trace $(F_Y^e)_*\mathcal E_n\to\mathcal E_m$, obtained by pushing forward the trace on $X$. Its generic image contains the trace of the subsystem vanishing on $qR'$ because $qR'\geq R$. This is the desired fixed-cost map.
\end{proof}

\begin{corollary}[Fixed-cost recovery of base positivity]\label{arith:cor:fixed-duality}
If the fibration in Theorem~\ref{arith:thm:fixed-cost} is separable and $X$ is smooth, then for every $m\geq m_0$ and every sufficiently large $q=p^e$ one has
\[
 mK_X-(1-q^{-1})f^*K_Y+q^{-1}f^*J\simq E_{m,q},\qquad E_{m,q}\geq0.
\]
In particular $mK_X-f^*K_Y$ is pseudo-effective for each such $m$. If $Y$ is of general type then $K_X$ is big. This yields a fixed base penalty in the numerical recovery of base positivity.
\end{corollary}
\begin{proof}
One nonzero component of \eqref{arith:eq:fixed-cost} has a nonzero duality adjoint
\[
 \OO_Y(-J)\longrightarrow (F_Y^e)^*\mathcal E_m\otimes\omega_Y^{1-q},
\]
since the smooth base has finite flat Frobenius with relative dualizing line $\omega_Y^{1-q}$. This produces a section on the raw Frobenius base change of $m\pi^*K_X+(1-q)g^*K_Y+g^*J$, by flat base change and the projection formula. The raw base change is integral by separability and the connected-constants condition, together with finite flatness over $X$. Thus the section is nonzero at its generic point and finite norm descent, after normalization if necessary, gives the displayed relation. The pseudo-effective conclusion is closure of the pseudo-effective cone in the finite-dimensional numerical divisor space. When $K_Y$ is big, choose large $q$ so that $(1-q^{-1})K_Y-q^{-1}J$ is big. Write $mD\simq f^*A+E$ with $A$ big and $E\geq0$, using this choice of $q$. Given a very ample divisor $A_X$ on $X$, arithmetic bigness supplies $l$ and a nonzero section on $P$ of $lD_P-A_X|_P$. After twisting by a fixed sufficiently ample divisor $B_0$ on the base this extends to a nonzero global section of $lD-A_X+f^*B_0$. For a sufficiently large divisible $t$, $tA-B_0$ is rationally effective. Adding $tE$ and its pullback shows $(tm+l)D-A_X\simq E'\geq0$. This is Kodaira's criterion for bigness. For inseparable $f$ the raw base change can be nonreduced and a nonzero section might vanish on its reduction; we do not infer the same norm argument in that case.
\end{proof}

\section{General-type fibres over curves and equality rigidity}\label{arith:sec:rigidity}
For the remainder of this section the base $B$ is a smooth projective curve of positive genus. Each nonzero $\mathcal E_m$ is a vector bundle. For a vector bundle $V$ write $\mu_{\min}(V)$ and $\mu_{\max}(V)$ for the extremal Harder--Narasimhan slopes and $V^{\geq a}$ for its saturated truncation of slopes at least $a$. We use the standard Hom vanishing if the source minimum slope exceeds the target maximum slope.

\begin{lemma}[Positive slope gives maximal ordinary growth]\label{arith:lem:positive-arith}
Let $f:X\to B$ be a projective surjective morphism from a normal projective integral variety to a smooth projective curve with geometrically integral generic fibre $P$. Let $D$ be a Cartier divisor whose restriction to $P$ is big, and put $\mathcal E_m=f_*\OO_X(mD)$. Then $D$ is big if and only if $\mu_{\max}(\mathcal E_m)>0$ for some $m>0$ with $\mathcal E_m\ne0$. No canonical-divisor or geometric smoothness hypothesis is needed.
\end{lemma}
\begin{proof}
If $D$ is big, Kodaira's lemma gives a nonzero section of $mD-f^*L$ for some $m>0$ and any fixed positive-degree Cartier line $L$ on $B$. It induces a positive-slope line subsheaf of $\mathcal E_m$. Conversely, $f$ is flat over the curve by integrality, and the nonzero $\mathcal E_m$ are vector bundles. Pull the positive-slope first Harder--Narasimhan subbundle of $\mathcal E_m$ back by a sufficiently high finite Frobenius map of the base curve. Its slope is multiplied by a power of $p$. Riemann--Roch on that curve, after tensoring by the inverse of a fixed positive-degree line, gives a nonzero section. Thus there is a nonzero map from a positive-degree line $L$ into the pulled-back direct image. The absolute Frobenius notation here can be replaced by the corresponding relative Frobenius map from the inverse twist of the curve. The raw finite flat base change $X'$ is integral, by geometric integrality of the generic fibre and flatness. Flat base change identifies the pulled-back direct image with the direct image of the pulled-back Cartier divisor $D'$ on $X'$. We obtain a nonzero section of $mD'-f'^*L$. For large $a$, the bundle $f'_*\OO_{X'}(lD')\otimes L^a$ is globally generated, where $l$ is fixed with a birational generic linear system. Multiplication by the $a$-th power of the given section retains this generic system in degree $l+am$. Independently, multiplying sections of $L^a$ by the same power retains the base field in degree $am$. Ratios in a common divisible degree have transcendence degree at least $1+\dim P$ by restriction to the generic fibre: the base field and the birational fibre ratios together generate a subfield of transcendence degree $1+\dim P$. For finitely many such ratios in two degrees, represent them all in the sum of these degrees by multiplying numerator and denominator by a fixed nonzero section of the other system. Hence $D'$ is big; finite descent (normalize $X'$ if necessary and apply Lemma~\ref{lem:finite}) gives the claim. No canonical divisor of a nonnormal raw base change is used.
\end{proof}

\Needspace{5\baselineskip}
\begin{corollary}[A sharper rank threshold over curves]\label{arith:cor:rank-threshold}
Under the assumptions of Theorem~\ref{arith:thm:fixed-cost}, let $Y=B$ be a smooth projective curve of genus $\gamma\geq1$. Let $\mathcal E_m^{\geq\gamma-1}$ be the Harder--Narasimhan truncation formed by the graded pieces of slope at least $\gamma-1$. Then, for all sufficiently large $m$,
\[
 \operatorname{rk}\mathcal E_m^{\geq\gamma-1}\geq h^0(P,mD_P-R'),\qquad
 \operatorname{rk}(\mathcal E_m/\mathcal E_m^{\geq\gamma-1})=O(m^{r-1}).
\]
Its generic subsystem contains the indicated fixed-divisor system and is birational over $k(B)$. If $X$ is smooth and $\gamma\geq2$, then $X$ is of general type. 
\end{corollary}
\begin{proof}
The Frobenius direct image of a line on a positive-genus curve is semistable (Sun's theorem \cite{SunFrob329} in genus at least two, and the equal-slope Frobenius diagonal filtration in genus one). Its slope is
\[
 \mu((F_B^e)_*\OO_B(-J))=\gamma-1-\frac{\deg J+\gamma-1}{q}.
\]
For fixed $m$, if the quotient by the indicated truncation is nonzero, its maximal slope is strictly smaller than $\gamma-1$. For all sufficiently large $q$ the source slope is strictly greater than that maximal slope. Hence the composite of \eqref{arith:eq:fixed-cost} with this quotient is zero by slope Hom-vanishing. The resulting generic image inside the truncation contains the asserted fixed-divisor subsystem. The dimension and birational assertions follow from Theorem~\ref{arith:thm:fixed-cost}. For a smooth total space in genus at least two the nonzero truncation gives a positive maximal slope, so Lemma~\ref{arith:lem:positive-arith} gives bigness. For a normal total space we use only the sheaf and generic subsystem assertions here.
\end{proof}

\begin{corollary}[Birational transfer of the fixed subsystem]\label{arith:cor:birational-threshold}
Let $f:X\to B$ satisfy the hypotheses of Theorem~\ref{arith:main:big}, and let $P_0$ be its regular projective birational model with nef and big $K_{P_0}$. With $\mathcal E_j=f_*\OO_X(jK_X)$, for some fixed effective Cartier divisor $R_0$ on $P_0$ and all sufficiently large $j$, the generic truncation $\mathcal E_j^{\geq g(B)-1}$ contains
\[
 H^0(P_0,jK_{P_0}-R_0)\subseteq H^0(P_0,jK_{P_0})=H^0(P,jK_P).
\]
The codimension of this subsystem is $O(j^{r-1})$, and it is birational over $k(B)$. The divisor $R_0$ can be taken to be the one in the imposed-vanishing trace of Lemma~\ref{arith:lem:absolute-trace} for the compactification of $P_0$. Moreover, in the nonbig elliptic case, for some $l>0$ and some $0\ne u_0\in H^0(P,lK_P)$,
\begin{equation}\label{arith:eq:multiplier-generic}
 u_0\,H^0(P,jK_P)\subseteq (U_{l+j})_\eta\qquad(j\geq0).
\end{equation}
If $g(B)\geq2$ then $K_X$ is big.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{arith:prop:visible-model} and the normal-total-space version of Theorem~\ref{arith:thm:fixed-cost} to $V\to B$. Corollary~\ref{arith:cor:rank-threshold} gives the fixed system on $P_0$. The isomorphism \eqref{arith:eq:visible-algebra} preserves the Harder--Narasimhan filtration, all multiplication maps and absolute traces, and its generic identification is precisely the stated equality of canonical section rings. The dimension of the fixed-divisor system on the nef model is given by Theorem~\ref{arith:thm:fixed-cost}; its field is the original arithmetic function field. If $g(B)\geq2$, the truncation is nonzero and has positive slopes, so Lemma~\ref{arith:lem:positive-arith} applies on the original smooth total space: $K_P$ is big by the canonical ring comparison. For elliptic $B$ with $K_X$ nonbig, all nonzero $\mathcal E_j$ have nonpositive maximal slope by that lemma. Choose $l$ beyond the threshold and a nonzero section $u_0$ of $lK_{P_0}-R_0$, using bigness. Its product with every section of $jK_{P_0}$ belongs to the fixed system of degree $l+j$, which is contained in the zero-slope truncation. Transport by \eqref{arith:eq:visible-algebra} to get \eqref{arith:eq:multiplier-generic}. The use of a multiplier rather than a fixed Cartier divisor on $P$ is important: $P$ itself need not have nef canonical class, and a divisor of $P_0$ may not be visible on $P$.
\end{proof}

\subsection{Characters of degree-zero bundles}
On an elliptic curve all semistable vector bundles are strongly semistable. Finite isogeny pullback preserves semistability: the separable part preserves semistability on curves, and the purely inseparable part is, up to isomorphism of smooth curve twists, a power of relative Frobenius. For example, a destabilizing first Harder--Narasimhan subbundle of a Frobenius pullback would be horizontal for the canonical connection, since the cotangent line is trivial and the second fundamental form vanishes by slopes. Cartier descent then contradicts semistability of the original bundle. Thus the degree-zero semistable bundles form a tensor category of numerically flat bundles; their maps have images and kernels which are again degree-zero semistable bundles. We recall the additional property used below. By the elliptic bundle classification (\cite{Atiyah,Oda}; see also \cite[Section 7]{Ejiri24}), each degree-zero semistable bundle is a direct sum of blocks whose Jordan--H\"older constituents are one degree-zero line class. Distinct character classes have zero Hom and Ext$^1$, by the degree-zero line-bundle criterion and Serre duality; this extends to their blocks by successive extensions. Tensor products of blocks have the product character. Consequently finite tensor algebras of such bundles carry gradings by every integral weight homomorphism on the subgroup generated by their line classes. These gradings are defined on the original curve, before pulling back by an isogeny.

\begin{lemma}[Propagation from two consecutive trivial degrees]\label{arith:lem:propagation}
Let $C$ be a smooth projective connected curve over $k$, with function field $K$. Let $P/K$ be a geometrically integral projective variety and $D_P$ a Cartier divisor. Suppose that $V=\bigoplus_{j\geq0} V_j$ is a graded algebra of numerically flat bundles on $C$, with $V_0=\OO_C$, whose generic algebra embeds in the section algebra of $D_P$. If $V_m$ and $V_{m+1}$ are nonzero trivial bundles for some $m>0$, and the degree-$m$ generic subsystem is birational, then every $V_j$ is trivial. The multiplication maps identify $V$ with the constant algebra of its global sections. No finite-generation assumption is required.
\end{lemma}
\begin{proof}
Let $\mathcal S\subseteq V$ be the algebra generated by $V_m$ and $V_{m+1}$. Each graded piece is the image of a finite sum of tensor products of these trivial bundles. Images and quotients in the category of numerically flat bundles are vector bundles \cite{LangerS}; hence every $\mathcal S_d$ is a degree-zero globally generated vector bundle and is trivial. We use also the dual observation that a degree-zero subbundle of a trivial bundle with locally free quotient is trivial: its dual is globally generated of degree zero. For a globally generated degree-zero bundle, sections independent at one point have nowhere-vanishing determinant, and give a trivialization.

Write $S=\mathcal S_\eta$, the generic graded algebra. Its localization at nonzero homogeneous elements has degree-zero part $K(P)$, since the degree-$m$ system is birational. The quotient of a nonzero element of $S_{m+1}$ by a nonzero element of $S_m$ gives a homogeneous fraction of degree one. Consequently every rational section of $jD_P$ is a degree-$j$ homogeneous fraction of $S$. Indeed, dividing by the $j$th power of this degree-one fraction gives a rational function, and every rational function is a quotient of homogeneous elements of $S$ of the same degree. For a $K$-basis of $(V_j)_\eta$, multiply its finitely many homogeneous denominators to find a nonzero $d\in S_l$, for some $l\geq0$, satisfying
\[
 d(V_j)_\eta\subseteq S_{l+j}.
\]
The denominator may initially depend on the generic point. To obtain a constant denominator, consider the bundle homomorphism
\[
 \mathcal S_l\longrightarrow V_j^\vee\otimes(V_{l+j}/\mathcal S_{l+j})
\]
induced by multiplication and projection. Its kernel is a numerically flat subbundle of the trivial bundle $\mathcal S_l$; its quotient is locally free by exactness of the numerically flat category. The kernel has nonzero generic rank by the displayed inclusion, and is trivial by the preceding observation. Choose a nonzero global section of it. Its generic value is nonzero, so multiplication by this section defines a generically injective map $V_j\to\mathcal S_{l+j}$, because the generic section algebra is a domain. This is a map in the numerically flat category, hence is a subbundle inclusion with locally free quotient. Its image is a degree-zero subbundle of a trivial bundle, and therefore $V_j$ is trivial. This works independently in each degree without further base change. Finally the maps between these trivial bundles are constant matrices in global trivializations since $H^0(C,\OO_C)=k$; thus their algebra structure is constant.
\end{proof}

\begin{lemma}[Integer weights on the arithmetic function field]\label{lem:weights}
Let $K$ be an infinite field and $P$ a normal projective integral $K$-variety with $\kb(P)\geq0$. Suppose $K^\times$ acts on $K(P)$ by $K$-automorphisms and that the field is generated over $K$ by nonzero $y_1,\ldots,y_N$ satisfying $\lambda\cdot y_i=\lambda^{b_i}y_i$ for $b_i\in\mathbb Z$. Then every $b_i$ is zero.
\end{lemma}
\begin{proof}
Suppose the weights generate $d\mathbb Z$ with $d>0$. By B\'ezout's identity a Laurent monomial $t$ in the $y_i$ has weight $d$. The field $K_0=K(y_i t^{-b_i/d}:1\leq i\leq N)$ is fixed pointwise and $K(P)=K_0(t)$. The orbit of $t$ is infinite, even if $p\mid d$, because the map $\lambda\mapsto\lambda^d$ has finite fibres. Hence $t$ cannot be algebraic over $K_0$.

Let $T$ be a normal projective $K$-model of $K_0$. Then $T\times_K\PP^1_K$ is a normal projective birational model of $P$, since the projection to $T$ is smooth. On the regular locus of $T$ the product formula for dualizing sheaves shows that the $j$th reflexive canonical power restricts on the generic ruling to $\OO_{\PP^1_{K_0}}(-2j)$. For $j>0$ a global section therefore vanishes at the generic point and hence everywhere. This contradicts $\kb(P)\geq0$.
\end{proof}

\Needspace{5\baselineskip}
\begin{theorem}[Variation and rigidity over an elliptic curve]\label{arith:thm:arith-product}
Let $f:X\to B$ be a fibration from a smooth projective variety onto an elliptic curve in arbitrary positive characteristic. Suppose its regular arithmetic generic fibre $P$, of dimension $r>0$, has a regular projective birational model $P_0$ with $K_{P_0}$ nef and big. There is the following dichotomy:
\[
 \begin{array}{ll}
 \text{(i)}&\kk(X)=r+1,\\[2pt]
 \text{(ii)}&\kk(X)=r\text{ and for some finite isogeny }B'\to B,\\
 &X\times_B B'\dashrightarrow Z\times_k B'\text{ is birational over }B'
 \end{array}
\]
for a projective integral variety $Z/k$. In (ii) the isogeny can be chosen to be a multiplication isogeny and the raw base change is integral. In particular, with $\Var_{\rm bir}(f)=0$ if the geometric generic fibre is birational to a constant variety and $1$ otherwise,
\[
 \kk(X)\geq \kb(P)+\Var_{\rm bir}(f).
\]
This variation assertion concerns the arithmetic dimension of $P$ even when its geometric normalization is not of general type. The isogeny need not be separable, and no assertion of an actual isomorphism of the original family is made. 
\end{theorem}
\begin{proof}
If some nonzero $\mathcal E_m$ has positive maximal slope then Lemma~\ref{arith:lem:positive-arith} gives (i). Otherwise all maximal slopes are nonpositive. Write $U_m=\mathcal E_m^{\geq0}$ for $m>0$ (with the zero-bundle convention), and $U_0=\OO_B$. These are numerically flat bundles (or zero), and by Corollary~\ref{arith:cor:birational-threshold} their generic systems are birational for all sufficiently large $m$. The multiplication maps take $U_i\otimes U_j$ into $U_{i+j}$ because Hom from a numerically flat bundle to a strictly negative maximal-slope bundle is zero. The images of tensor constructions are numerically flat subbundles, by the exactness of the numerically flat category (equivalently the equal-slope kernel/image argument on an elliptic curve).

\emph{Step 1: the trace comparison.} We first prove that the characters in $U_m$ are torsion for every sufficiently large $m$. Take the threshold at least two, so $n=1+(m-1)q$ tends to infinity with $q$; both $m$ and $n$ lie in the range of the fixed-subsystem statement. Work with the character blocks on the original base. Fix such an $m$, choose $q=p^e>1$ sufficiently large that $n=1+(m-1)q$ is in the fixed-subsystem range, and keep these two degrees fixed. On $P_0$ the absolute trace on the generic subsystem in degree $n$ vanishing along $qR_0$ is nonzero by the fixed-divisor trace argument in Theorem~\ref{arith:thm:fixed-cost}. Corollary~\ref{arith:cor:birational-threshold} places $H^0(P_0,nK_{P_0}-R_0)$ inside $(U_n)_\eta$, and hence also the smaller system with vanishing along $qR_0$. The trace comparison of Proposition~\ref{arith:prop:visible-model} identifies the trace on these arithmetic section spaces with the trace on $X$. Hence absolute trace restricts to a nonzero map $(F_B^e)_*U_n\to\mathcal E_m$. By finite duality on the elliptic curve its adjoint $U_n\to(F_B^e)^*\mathcal E_m$ is nonzero, and factors through $(F_B^e)^*U_m$ by slope vanishing; the negative HN quotients on an elliptic curve stay negative under Frobenius. No generically surjective adjoint is used.

\emph{Step 2: the arithmetic function-field obstruction.} Let $G$ be the finitely generated subgroup of $\operatorname{Pic}^0(B)(k)$ generated by the characters occurring in $U_m,U_n,U_{mn}$. For an arbitrary homomorphism $w:G\to\mathbb Z$, give each block its integral weight. In each degree the algebra generated by these three bundles is the image of a finite sum of tensor products of them in $U_j$. Each such source is a direct sum of blocks with characters in the generated group. Hom vanishing between distinct character blocks implies that its image has only those characters and that the kernel splits by character. The resulting weight grading on the image is compatible with multiplication, since characters multiply under tensor products. This construction takes place on the original base. At the arithmetic generic point, $\lambda\in K^\times$ acts on a vector of weight $b$ by multiplication by $\lambda^b$. These graded algebra automorphisms extend to the localization at nonzero homogeneous elements, since they preserve that multiplicative set. They act on its degree-zero field, which equals $K(P)$ by birationality in degree $m$. For a weight basis $s_0,\ldots,s_N$ of $(U_m)_\eta$, the ratios $s_i/s_0$ generate this field over $K$ and have integer weights. By Lemmas~\ref{arith:lem:regular-invariant} and~\ref{lem:weights}, the action is trivial. This uses the arithmetic function field before any inseparable extension of $K$.

\emph{Step 3: torsion of the characters.} All nonzero weight vectors in each of the three chosen degrees have the same weight, since otherwise the ratio of two such vectors would not be invariant. Denote the respective weights by $w_m,w_n,w_{mn}$. Choose nonzero weight vectors in degrees $m$ and $n$. Their respective $n$th and $m$th powers are nonzero because the generic algebra is a domain. Both powers belong to degree $mn$, and the grading is compatible with multiplication; hence
\[
 nw_m=w_{mn},\qquad mw_n=w_{mn}.
\]
On the other hand, the nonzero map $U_n\to(F_B^e)^*U_m$ has a nonzero component between character blocks. If their line characters on the original base are $L$ in $U_n$ and $M$ in $U_m$, Hom vanishing between distinct blocks forces $L\simeq M^{\otimes q}$. Thus $w_n=qw_m$. Substitution gives $(q-1)w_m=0$, since $n=1+(m-1)q$. These are equalities in $\mathbb Z$, not in the ground field of characteristic $p$, so $w_m=0$ also when some weights are divisible by $p$. Because $w$ was arbitrary and the intersection of the kernels of all homomorphisms $G\to\mathbb Z$ is the torsion subgroup of $G$, every character of $U_m$ is torsion. The same argument applies to $m+1$, since all the fixed-subsystem and trace thresholds hold for every sufficiently large target degree, and $n$ may be taken arbitrarily large.

\emph{Step 4: one isogeny for every degree.} Kill the finitely many characters of $U_m\oplus U_{m+1}$ by a multiplication isogeny. After that each block has a filtration with trivial line quotients. A sufficiently high further multiplication by $p$ trivializes these finitely many unipotent bundles: induct on the filtration length, and use that $[p]^*$ kills $H^1(B,\OO_B)$ by the tangent map on the dual abelian variety. Let $\beta:B'\to B$ be the composite, so both $\beta^*U_m$ and $\beta^*U_{m+1}$ are trivial. The raw finite flat base change is integral: the original fibration to a smooth curve is separable by the $p$-rank-one argument, and has geometrically integral generic fibre; flatness rules out extra vertical components or nilpotents after the finite base change.

Apply Lemma~\ref{arith:lem:propagation} to the pulled-back zero-slope algebra over $B'$. Its generic graded pieces are embedded in the section algebra of the pullback of $D_P$, by flat base change and geometric integrality of the raw generic fibre. Since the two consecutive degrees are trivial and degree $m$ is birational, all $\beta^*U_j$ are trivial, simultaneously, for this same isogeny. Write $\pi:X'=X\times_B B'\to X$. Because every semistable bundle on an elliptic curve is strongly semistable, finite pullback preserves the strict negativity of the maximal slope of $\mathcal E_j/U_j$ (for finite separable pullback use preservation of semistability, and for inseparable pullback use strong semistability). Thus
\[
 H^0(B',\beta^*U_j)=H^0(B',\beta^*\mathcal E_j)=H^0(X',j\pi^*D)
\]
for every $j$, by the negative-slope vanishing of the quotient and flat base change. Consequently the constant algebra of Lemma~\ref{arith:lem:propagation} is precisely $A=\bigoplus_{j\geq0}H^0(X',j\pi^*D)$. Its restriction to the geometric generic fibre is injective in each degree, and the algebra is integral. The fixed-divisor rank theorem shows that the restriction of its degree-$j$ system is birational for every sufficiently large $j$.

Let $S$ be the $k$-subalgebra of $A$ generated by $A_m$, regraded so that $A_m$ has degree one. It is a finitely generated graded domain. By the already established constant algebra identification, its base extension to $k(B')$ is the graded algebra generated by the degree-$m$ generic subsystem of $\beta^*U_m$. Thus $Z=\operatorname{Proj}_k S$ has scalar extension equal to the projective image of the raw generic fibre under this subsystem. That rational map is birational by Corollary~\ref{arith:cor:birational-threshold}, since birationality of the chosen system persists under field extension. It gives a birational map over $B'$ from $X'$ to $Z\times_k B'$. In particular the sections of the trivialized subsystem give Iitaka dimension at least $r$ for the pullback of $K_X$, and finite norm descent gives $\kk(X)\geq r$. It cannot be $r+1$ in the present nonpositive-slope case, since bigness would give a section of some $jK_X-f^*L$ for a positive-degree base line $L$, contradicting that slope condition. This proves (ii). No canonical divisor of the raw base change has been identified with the pulled-back canonical class.
\end{proof}

For the remaining numerical assertion, in the big case $\kk(X)=\kappa_\sigma(X,K_X)=r+1$. In the nonbig case $\kk(X)=r$ and $r\leq\kappa_\sigma(X,K_X)\leq r+1$; the top value would imply bigness, so $\kappa_\sigma(X,K_X)=r$. This proves the dimension assertions of Theorem~\ref{arith:main:big}, together with Corollary~\ref{arith:cor:birational-threshold} for higher genus.

\section{Canonical algebra and normalized model structure}\label{arith:sec:algebra}
\subsection{Recovery of the full normalized algebra}\label{arith:subsec:normal-algebra}
The proof has three steps. We recover the section ring on the normalized generic fibre by almost-integral closure over $k(B')$, descend its homogeneous pieces to $k$, and extend the resulting sections across the closed fibres. The power bound in Theorem~\ref{arith:thm:finite-gen} will then identify this algebra with the ordinary integral closure.

To see why \eqref{arith:eq:multiplier-generic} matters, let $S=k[x,y]$ with its standard grading and put $A_n=x^{\lceil\sqrt n\rceil}S_{n-\lceil\sqrt n\rceil}$ for $n>0$, $A_0=k$. Subadditivity of $\lceil\sqrt n\rceil$ makes this a graded subalgebra of $S$. Its rank fraction tends to one, and its large-degree systems recover $k(x/y)$, yet $y$ is not almost integral over $A$: the order along $x=0$ of a fixed witness cannot grow with $n$. Our recovery argument therefore uses the actual inclusion \eqref{arith:eq:multiplier-generic}, not just its dimension consequence.

For a graded $k$-domain $A=\bigoplus_{j\geq0}A_j$ with $A_0=k$, let $\mathcal Q(A)$ be its localization at all nonzero homogeneous elements, with the induced $\mathbb Z$-grading. Define
\begin{equation}\label{arith:eq:almost-integral}
 A^{\mathrm{ai}}_j=\{x\in\mathcal Q(A)_j:\ \exists\,0\ne c\in A_l,\ l\geq0,\quad
                 cx^n\in A_{l+nj}\ \text{for all } n\geq1\},\qquad j\geq0.
\end{equation}
These are $k$-vector spaces and $A^{\mathrm{ai}}=\bigoplus_{j\geq0}A^{\mathrm{ai}}_j$ is a graded algebra containing $A$. Indeed, for two elements of the same degree, the product of their witnesses works for their sum by the binomial formula, including the terms with exponent zero. The product of witnesses also works for the product of elements of possibly different degrees. This is the nonnegative homogeneous part of the almost-integral closure in the homogeneous fraction ring. It need not equal the ordinary integral closure $A^\dagger=\overline A^{\operatorname{Frac}(A)}$ of a general graded domain. We keep the two notations distinct until their equality is established in Theorem~\ref{arith:thm:finite-gen}.

\begin{lemma}[Descent of homogeneous almost-integral elements]\label{arith:lem:almost-integral-base}
Let $k$ be algebraically closed, let $A$ be a graded $k$-domain as above with each $A_j$ finite-dimensional, and let $K'$ be the function field of an integral $k$-variety. Put $A_{K'}=A\otimes_k K'$. If $A^{\mathrm{ai}}_j$ is finite-dimensional over $k$, then
\[
 (A_{K'})^{\mathrm{ai}}_j=A^{\mathrm{ai}}_j\otimes_k K'.
\]
\end{lemma}
\begin{proof}
The algebra $A$ remains a domain after field extension: this holds for each finitely generated $k$-subalgebra of $A$ by geometric integrality over the algebraically closed field, and passes to their directed union. Thus the homogeneous localization tensored with $K'$ embeds in $\mathcal Q(A_{K'})$. The inclusion from right to left follows from the algebra property and scalar extension of witnesses.

For the reverse inclusion write $x=a/b$ with $a,b\in A_{K'}$ homogeneous, $b\ne0$, and $\deg a=\deg b+j$, and choose a witness $c\in (A_{K'})_l$. On a nonempty affine open $S$ of a model of $K'$, the finitely many coefficients of $a,b,c$ in their respective graded pieces are regular. Shrink $S$ so that $b(s),c(s)$ are nonzero at every closed point. For each $n\geq1$ there is a multiplication map of trivial bundles on $S$
\[
 A_{l+nj}\otimes_k\OO_S\xrightarrow{\ \cdot b^n\ }
 A_{l+nj+n\deg b}\otimes_k\OO_S.
\]
It has full column rank at every closed point, since the specialized algebra is the domain $A$ and $b(s)\ne0$. The locus of smaller rank is closed and has no closed point on the finite-type $k$-scheme $S$, so it is empty. Locally a maximal minor is invertible, and the multiplication matrix is equivalent to the inclusion of a direct summand. Its image is thus a subbundle and its cokernel locally free. The regular section $ca^n$ has generic value in this image by the witness condition, so its image in the cokernel is zero everywhere. In particular $c(s)x(s)^n\in A_{l+nj}$ for every closed $s\in S$. This argument applies to each $n$ on the \emph{same} open $S$: we did not require simultaneous regularity of the coefficients of infinitely many quotient sections. Hence $x(s)\in A^{\mathrm{ai}}_j$ for all such $s$.

Write $V=A^{\mathrm{ai}}_j$ and choose a common nonzero homogeneous denominator $d$ for a finite basis of $V$ in $\mathcal Q(A)_j$. Then $dV$ is a fixed finite-dimensional subspace of $A_{\deg d+j}$. The multiplication map from $dV\otimes_k\OO_S$ by $b$ again has full column rank everywhere. The section $da$ lies in its image at every closed point, by the preceding specialization. The cokernel is locally free, and $S$ is reduced and of finite type over $k$, so a section zero at all closed points is zero. At the generic point this gives $x\in V\otimes_k K'$. This also covers $V=0$. The proof uses finite-dimensional homogeneous pieces, not finite generation of the graded algebra.
\end{proof}

\begin{theorem}[Full normalized direct-image rigidity]\label{arith:thm:normalized-algebra}
In the nonbig elliptic-base case of Theorem~\ref{arith:thm:arith-product}, choose the multiplication isogeny $\beta:B'\to B$ that trivializes all the $U_j$, and put $X'=X\times_B B'$. Let $\nu:\widehat X\to X'$ be normalization, $\widehat f:\widehat X\to B'$ the projection, $\widehat\pi:\widehat X\to X$ the composite finite morphism, and $\widehat D=\widehat\pi^*K_X$. Write $K'=k(B')$, $Q=\widehat X_{\eta'}$, and $L_Q=\OO_Q(\widehat D|_Q)$. Let $A=\bigoplus_j H^0(X',j\pi^*K_X)$ be the constant zero-slope algebra obtained above. Then all $A^{\mathrm{ai}}_j$ are finite-dimensional and there are graded algebra identifications
\begin{align}
 \bigoplus_{j\geq0} H^0(Q,L_Q^{\otimes j})&\simeq A^{\mathrm{ai}}\otimes_k K',\label{arith:eq:normalized-generic}\\
 \bigoplus_{j\geq0} \widehat f_*\OO_{\widehat X}(j\widehat D)&\simeq A^{\mathrm{ai}}\otimes_k\OO_{B'},\label{arith:eq:normalized-relative}\\
 \bigoplus_{j\geq0} H^0(\widehat X,j\widehat D)&\simeq A^{\mathrm{ai}}.\label{arith:eq:normalized-global}
\end{align}
They are induced by the original section maps and use the same isogeny, with no additional change of the base. Moreover there exists a single nonzero homogeneous $c_0\in A$ with $c_0A^{\mathrm{ai}}\subseteq A$.
\end{theorem}
\begin{proof}
The raw $X'$ is integral, its generic fibre $P'=P\times_K K'$ is geometrically integral, and its normalization is finite. By localization $Q$ is the normalization of $P'$. In particular $Q$ is normal projective, has the same function field as $P'$, and $L_Q$ is the pullback of the line $L'=\OO_{P'}(\pi^*D|_{P'})$. Since $P'$ is geometrically integral, its function field is a regular extension of $K'$; the same holds for $Q$, which is therefore geometrically integral. The line $L_Q$ is big, since $K_P$ is big; it need not be nef. Let $u_0$ be the multiplier in \eqref{arith:eq:multiplier-generic}. By field extension and the constant zero-slope identification,
\begin{equation}\label{arith:eq:large-sandwich}
 u_0 H^0(P',(L')^{\otimes j})\subseteq A_{l_0+j}\otimes_k K'
 \subseteq H^0(P',(L')^{\otimes(l_0+j)})\qquad(j\geq0),
\end{equation}
where $l_0=\deg u_0$ and $u_0$ now denotes the scalar-extended section. The inclusion on the left is uniform in $j$.

Let $\nu_Q:Q\to P'$ be the finite normalization. Its conductor is a nonzero ideal in $\OO_Q$ whose pushforward is contained in $\OO_{P'}$. Choose an effective Cartier divisor $T$ on $Q$ with $\OO_Q(-T)$ contained in this ideal: a sufficiently ample twist of the ideal has a nonzero section, which gives such a Cartier divisor since $Q$ is integral. Thus $\nu_{Q*}\OO_Q(-T)\subseteq\OO_{P'}$. Tensoring by the pullback line and using the projection formula gives the corresponding inclusions with any Cartier twist from $P'$.

Choose $t>0$ and $0\ne v\in H^0(Q,L_Q^{\otimes t}(-T))$, possible by bigness. With $u=\nu_Q^*u_0\,v$ and $l=l_0+t$, for every $j\geq0$ and every $x\in H^0(Q,L_Q^{\otimes j})$ we have
\begin{equation}\label{arith:eq:uniform-witness}
 u\in A_l\otimes K',\qquad ux^n\in A_{l+nj}\otimes K'\quad(n\geq1).
\end{equation}
Indeed $vx^n$ descends through the conductor to $P'$ and multiplication by $u_0$ then puts it into the constant subsystem by \eqref{arith:eq:large-sandwich}. The same holds for $n=0$. In particular $x=(ux)/u$ belongs to the homogeneous fraction ring of $A_{K'}$. This is one witness $u$ for every degree and every section, without any nefness assertion about $L_Q$.

Conversely, an element of $(A_{K'})^{\mathrm{ai}}_j$ is a rational section of $L_Q^{\otimes j}$ by the embedding of $A_{K'}$ in the section algebra on $Q$. If $cx^n$ is a section for every $n$ and $c\ne0$ is a homogeneous section, then at each prime divisor $F$ of the normal variety $Q$ the orders satisfy $\operatorname{ord}_F(c)+n\operatorname{ord}_F(x)\geq0$. Letting $n$ grow gives $\operatorname{ord}_F(x)\geq0$. Normality extends the rational section across codimension at least two. We have proved exactly
\[
 (A_{K'})^{\mathrm{ai}}_j=H^0(Q,L_Q^{\otimes j}).
\]
The scalar extension $A^{\mathrm{ai}}_j\otimes_k K'$ embeds in this finite-dimensional space: localization at nonzero homogeneous elements of $A$ commutes with tensoring by $K'$ and embeds in the homogeneous fraction ring of the domain $A_{K'}$. Thus $A^{\mathrm{ai}}_j$ is finite-dimensional before applying Lemma~\ref{arith:lem:almost-integral-base}; the lemma does not presuppose the desired generic equality. It now gives \eqref{arith:eq:normalized-generic}. Expand the common witness $u$ of \eqref{arith:eq:uniform-witness} as $\sum_i c_i\otimes\lambda_i$ in $A_l\otimes K'$, with the $\lambda_i$ linearly independent over $k$. For any $x\in A^{\mathrm{ai}}_j$, membership of $ux$ in $A_{l+j}\otimes K'$ implies $c_i x\in A_{l+j}$ for each $i$: apply scalar extension to the quotient of the degree-$l+j$ homogeneous fraction space by $A_{l+j}$. Any nonzero $c_i$ is the asserted $c_0$, simultaneously for all $j$.

To pass from the generic equality to the whole curve, use the valuation argument once more, now on the normal total space $\widehat X$. Every $x\in A^{\mathrm{ai}}_j$ is a rational section of $j\widehat D$; its witness $c\in A$ gives $cx^n$ regular everywhere on $\widehat X$ for all $n$. Testing at each prime divisor shows that $x$ itself is regular. Therefore the evaluation map
\[
 A^{\mathrm{ai}}_j\otimes_k\OO_{B'}\longrightarrow
 \widehat f_*\OO_{\widehat X}(j\widehat D)
\]
is defined globally. It is an isomorphism at the generic point by \eqref{arith:eq:normalized-generic}. Both sides are vector bundles over the smooth curve, so it is injective with torsion cokernel. In positive rank, the length of the cokernel (summed over closed points) is the degree of the target determinant, since the source is trivial. A positive length would therefore give positive maximal slope. The generic fibre $Q$ is geometrically integral, as shown at the start of the proof, and $\widehat D|_Q$ is big; thus Lemma~\ref{arith:lem:positive-arith} applies to this normal total space and Cartier divisor. It would force $\widehat D$ to be big, contradicting finite descent of $\kk(\widehat X,\widehat D)=r$. Hence the length is zero and the cokernel vanishes. This argument is specific to the nonbig equality case; generic triviality alone would not control the lattices at the closed points. The zero-rank case is immediate. These evaluation isomorphisms preserve multiplication and, since $H^0(B',\OO_{B'})=k$, give \eqref{arith:eq:normalized-relative} and \eqref{arith:eq:normalized-global}. No separate identification of the absolute Iitaka field is necessary.
\end{proof}

\subsection{Bounded Frobenius descent and finite generation}\label{arith:subsec:frob-normalization}
Almost-integral closure was useful in recovering the generic algebra because it avoided any finite-generation hypothesis. In the present geometric situation the normalization admits a stronger, uniformly bounded integral comparison. It comes from the height of the finite base change, not from the choice of section degree.

\begin{lemma}[Uniform powers through the raw base change]\label{arith:lem:bounded-powers}
Let $\beta:C'\to C$ be a finite isogeny of elliptic curves over $k$, of inseparable degree $Q_\beta=p^h$. Let $V\to C$ be a fibration with $V$ smooth and projective. Set $V'=V\times_C C'$ and let $\nu:\widetilde V\to V'$ be normalization. For any line bundle $L$ on $V$, write $L'$ for its pullback. Factor $\beta$ through its finite \'etale stage $C_s\to C$ and set $V_s=V\times_C C_s$. For every open $U_s\subseteq C_s$, every $j\geq0$, and every section $s$ of $\nu^*(L')^j$ over the inverse image of $U_s$, the section $s^{Q_\beta}$ descends to a section of the corresponding power of the pulled-back line on $V_s|_{U_s}$. In particular it descends to the raw cover over the corresponding open of $C'$. This also holds for local functions ($j=0$).
\end{lemma}
\begin{proof}
Factor $\beta$ as $C'\to C_s\to C$ with the first map purely inseparable of degree $Q_\beta$ and the second finite \'etale. The intermediate $V_s=V\times_C C_s$ is smooth over $k$, and is integral by geometric integrality of the generic fibre and flatness over the curve. The raw $V'$ is integral for the same reason. Its finite map to $V_s$ is a universal homeomorphism. On an affine open $\Spec R$ of $V_s$, let $\Spec R'$ be its inverse image on $V'$ and $\Spec S$ that on $\widetilde V$. The fraction field extension of $R'$ over $R$ is purely inseparable of degree at most $Q_\beta$ (it has degree $Q_\beta$ here by geometric integrality). Thus for every $u\in S$, $u^{Q_\beta}$ belongs to $\operatorname{Frac}(R)$ and is integral over $R$. Normality of $R$ gives $u^{Q_\beta}\in R\subset R'$. This proves the local algebra assertion; for arbitrary opens of $V'$ one may restrict the affine comparison, or use the homeomorphism with $V_s$. Trivialize the line on $V_s$ locally and apply the stronger conclusion $u^{Q_\beta}\in R$ to the coefficient functions. On overlaps the transition functions are raised to the same power, so the descended sections glue on $V_s$, not merely on $V'$. Every open of $C'$ is the inverse image of an open of $C_s$ because the radicial stage is a universal homeomorphism. No identification of a canonical line on $\widetilde V$ with a pullback canonical line is involved.
\end{proof}

\begin{theorem}[Integral closure and a finite-generation criterion]\label{arith:thm:finite-gen}
In Theorem~\ref{arith:thm:normalized-algebra}, denote $Q_\beta=\deg_{\rm insep}\beta$, let
\[
 R=\bigoplus_{j\geq0}H^0(X,jK_X),\qquad
 \mathcal R=\bigoplus_{j\geq0} f_*\OO_X(jK_X),\qquad
 \mathcal R'=\beta^*\mathcal R.
\]
Then the algebra $A^{\mathrm{ai}}$ of Theorem~\ref{arith:thm:normalized-algebra} equals the ordinary integral closure $A^\dagger=\overline A^{\operatorname{Frac}(A)}$, and
\begin{equation}\label{arith:eq:power-sandwich}
 (A^\dagger)^{Q_\beta}\subseteq A,\qquad
 A\otimes_k\OO_{B'}\subseteq\mathcal R'
 \subseteq A^\dagger\otimes_k\OO_{B'}.
\end{equation}
Here $(A^\dagger)^{Q_\beta}=\{a^{Q_\beta}:a\in A^\dagger\}$ denotes the Frobenius-power subring. Every local section of the last algebra has $Q_\beta$-th power in the first. The following are equivalent:
\begin{enumerate}
\item $K_{P_0}$ is semiample for the regular nef-big model in Theorem~\ref{arith:main:big};
\item $A^\dagger$ is a finitely generated $k$-algebra;
\item $A$ is a finitely generated $k$-algebra;
\item $R$ is a finitely generated $k$-algebra;
\item $\mathcal R$ is a finite-type $\OO_B$-algebra.
\end{enumerate}
When they hold, the inclusions in \eqref{arith:eq:power-sandwich} induce finite birational universal homeomorphisms
\begin{equation}\label{arith:eq:model-sandwich}
 Z^\dagger\times_k B'\longrightarrow W\times_B B'
 \longrightarrow Z_A\times_k B',
\end{equation}
where $W=\operatorname{Proj}_B\mathcal R$, $Z^\dagger=\operatorname{Proj}_k A^\dagger$ and $Z_A=\operatorname{Proj}_k A$. In particular the first arrow is the normalization of the raw relative canonical model. In this case $\mathcal R$ is also finite as an $R\otimes_k\OO_B$-module, and the absolute sections induce a finite surjection
\[
 W\longrightarrow (\operatorname{Proj}_k R)\times_k B.
\]
The assertions do not require $K_X$ to be relatively nef or relatively semiample.
\end{theorem}
\begin{proof}
We first prove the ring comparison without any finiteness hypothesis. Theorem~\ref{arith:thm:normalized-algebra} identifies $A^{\mathrm{ai}}$ with the global section ring of $\widehat D$ on the normal variety $\widehat X$. Lemma~\ref{arith:lem:bounded-powers}, applied to the canonical line on $X$, sends each homogeneous section to a global section on $X'$, namely an element of $A$ in degree multiplied by $Q_\beta$. Additivity of the Frobenius power proves $(A^{\mathrm{ai}})^{Q_\beta}\subseteq A$. In particular $A^{\mathrm{ai}}$ is integral over $A$. The common witness $c_0$ of Theorem~\ref{arith:thm:normalized-algebra} shows that the two rings have the same fraction field.

The full section ring of a Cartier divisor $D_0$ on a normal integral variety $V_0$ is integrally closed. Indeed, after a rational trivialization it is the subring of $k(V_0)[t]$ consisting of polynomials $\sum_j a_j t^j$ with $v_F(a_j)+j\operatorname{coeff}_F D_0\geq0$ at every prime divisor $F$ of $V_0$. It is the intersection of $k(V_0)[t]$ with the valuation rings of the corresponding Gauss valuations on $k(V_0)(t)$. This argument works on nonproper normal varieties and without finite generation. Applied to $\widehat X$ it proves normality of $A^{\mathrm{ai}}$ and hence $A^{\mathrm{ai}}=\overline A^{\operatorname{Frac}(A)}=A^\dagger$. We use $A^\dagger$ for this common algebra from now on. Flat base change and finite normalization give the middle inclusion in \eqref{arith:eq:power-sandwich}, and the first inclusion is the zero-slope algebra. Since $A^\dagger$ is constant on $B'$, the $Q_\beta$-th power of any local finite sum of its homogeneous elements with regular coefficients belongs to $A\otimes_k\OO_{B'}$. This is stronger than descent merely to the raw direct image.

We recall the elementary nef-big finite-generation criterion over an arbitrary field: a nef and big Cartier divisor $D_0$ on a normal projective variety is semiample if its section ring is finitely generated, and the converse holds. For the nontrivial direction take a Veronese generated in degree one and normalize the blowup of the corresponding base ideal. Write $mD'_0=P_0+F_0$ with $D'_0$ the pullback, $P_0$ free and $F_0\geq0$. All multiples of the moving system have this fixed part multiplied by their degree. The image of $P_0$ has full dimension, and the system can be taken birational. Thus equality of section growth and the volume formula for nef divisors give $(mD'_0)^d=P_0^d$ in dimension $d$. Replacing one factor at a time shows $F_0P_0^{d-1}=0$, since all the differences are nonnegative intersections with $F_0$. After normalizing the image the resulting map is birational. Any nonexceptional prime in $F_0$ would have positive intersection with $P_0^{d-1}$, by ampleness on the image. Consequently $F_0$ is exceptional and relatively nef (it is the difference of $mD'_0$ and the pullback of an ample line). The negativity lemma gives $F_0=0$, proving semiampleness on the original variety. The converse follows by the projection formula and Serre's finite-generation theorem for section modules of coherent sheaves over an ample line. This proof uses neither resolution nor a minimal-model theorem.

For the five equivalences, the implications proved below are $(1)\Rightarrow(2)$, $(2)\Leftrightarrow(3)$, $(3)\Rightarrow(4)\Rightarrow(2)$, and $(2)\Rightarrow(5)\Rightarrow(1)$. In particular finite generation of the relative or absolute ring is not used to obtain the uniform power bound or the normalization identity.

If (1) holds, the arithmetic ring $R(P_0,K_{P_0})$ is finitely generated, hence so is $R(P,K_P)$ by \eqref{arith:eq:visible-algebra} on the generic fibre. The raw generic section ring $S'=\bigoplus_j H^0(P',(L')^{\otimes j})$ is its scalar extension to $K'$, and is therefore Noetherian. The conductor section $v$ from the proof of Theorem~\ref{arith:thm:normalized-algebra} descends to a nonzero element of $S'$ by the same conductor inclusion (apply it to the section $1$ in degree zero). It sends the full normalized generic ring $S_Q=\bigoplus_j H^0(Q,L_Q^{\otimes j})$ into $S'$ by multiplication. Here $S'$ and $S_Q$ are viewed inside the rational graded section algebra of the same function field; this comparison does not require the normalizing morphism to be flat. Thus $S_Q$ is an $S'$-submodule of the finite $S'$-module $v^{-1}S'$ inside their common homogeneous fraction ring. It is finite over $S'$, so is finitely generated over $K'$. By \eqref{arith:eq:normalized-generic} this is $A^\dagger\otimes_k K'$. Finite generation descends to $k$: expand finitely many homogeneous generators in finite sums of constant sections with $K'$-coefficients and use faithful flatness. This proves (2) without assuming $L_Q$ is nef. The reverse implication to (1) will follow through (5), using the nef-big criterion on $P_0$, not on the original $P$.

If (2) holds, $A^\dagger$ is finite as a module over its $Q_\beta$-power subring: for finitely many algebra generators use monomials with exponents less than $Q_\beta$, since $k$ is perfect. It is therefore module-finite over $A$, and the Artin--Tate lemma \cite[Tag 00IS]{Stacks} proves (3). Conversely (3) implies (2) by finiteness of normalization of a finitely generated domain over a field.

The finite flat map $X'\to X$ shows that $A$ is integral over $R$. In a local trivialization of $jK_X$, the characteristic polynomial of multiplication by any section of degree $j$ on the finite locally free algebra of the cover has coefficients that glue as sections in degrees $ij$ on $X$; the Cayley--Hamilton identity supplies the integral equation. If (3) holds, $A$ is a finitely generated $R$-algebra and integral, hence is a finite $R$-module. Artin--Tate proves (4). Conversely if (4) holds, $A^\dagger$ is integral over $R$ by transitivity. Via a rational trivialization of the pullback line, its fraction field is algebraic over $\operatorname{Frac}(R)$ inside $k(\widehat X)(t)$, with $t$ an indeterminate marking the degree. This ambient field is finitely generated over $\operatorname{Frac}(R)$ because it is finitely generated over $k\subseteq\operatorname{Frac}(R)$. The relative algebraic closure of $\operatorname{Frac}(R)$ in it is finite \cite[Tag 037J]{Stacks}. This is a bound on the degrees of finite \emph{subextensions}, not just on degrees of individual elements. Consequently the full fraction field of $A^\dagger$ lies in a finite extension of $\operatorname{Frac}(R)$. Thus $A^\dagger$ is contained in the finite normalization of $R$ in a finite field extension. As an $R$-submodule of that finite module over the Noetherian ring $R$, it is finite. In particular it is finitely generated over $k$, proving (2). The finite-field-extension step cannot be replaced by integral dependence alone.

If (2) and (3) hold, the final algebra in \eqref{arith:eq:power-sandwich} is finite over the first. On affine opens of $B'$, the first is a finitely generated algebra over the coordinate ring, so is Noetherian. The intermediate $\mathcal R'$ is a submodule of this finite module and hence is finite over the first algebra. It is of finite type over $\OO_{B'}$. Finite type of algebras descends under the finite faithfully flat isogeny, proving (5). Conversely (5) gives finite generation of $R(P,K_P)$ by localization, hence of $R(P_0,K_{P_0})$ by the canonical ring identification. Since $K_{P_0}$ is nef and big, the nef-big criterion gives (1). This also proves that the condition on the nef model is independent of the choice of such a regular model.

Finally, the graded inclusions in \eqref{arith:eq:power-sandwich} are finite when these conditions hold. Taking relative Proj gives \eqref{arith:eq:model-sandwich}, since Proj commutes with base change. Here the power condition ensures that the irrelevant ideals have the same radicals after extension. On the standard affine charts obtained by inverting a positive-degree homogeneous element of the first algebra, every element in the degree-zero localization of the last has $Q_\beta$-th power in the degree-zero localization of the first. The inclusions are integral and induce universal homeomorphisms (the power criterion, \cite[Tag 0BRA]{Stacks}); the same holds for the intermediate maps. They are birational: inverting the common homogeneous witness $c_0$ makes the three graded algebras identical, hence identifies dense opens of their Proj. We may multiply $c_0$ by a nonzero positive-degree element of $A$ to ensure it has positive degree. We have $Z^\dagger$ normal by normality of its graded algebra. Its product with the smooth curve is normal over the algebraically closed field. The first finite birational map therefore identifies this product with the normalization of the intermediate integral relative model.

For the assertion over the original base, $A$ is finite over $R$, so $\mathcal R'$ is finite over $R\otimes_k\OO_{B'}$. The inclusions come from pullback of the original absolute sections. Faithfully flat descent of finite generation of modules along $\beta$ gives the asserted finiteness of $\mathcal R$ over $R\otimes_k\OO_B$; the inclusion can also be tested after this flat base change. For clarity, a finite inclusion of nonnegatively graded finite-type algebras induces a finite surjection on Proj in this situation. Every positive-degree homogeneous element of the larger algebra satisfies a homogeneous monic equation over the smaller algebra (take the homogeneous part of an integral equation of the appropriate degree). This gives equality of radicals of the extended irrelevant ideals. After passing to a common sufficiently divisible Veronese, both algebras are of finite type and the smaller is generated in degree one; the larger Veronese remains a finite module over the smaller (the Veronese of a finite graded module over a finite-type nonnegative graded algebra is finite over the Veronese algebra). On a chart where one of its degree-one generators is inverted, the degree-zero localization of the larger Veronese algebra is a finite module over the corresponding localization of the smaller: divide homogeneous module generators by the appropriate powers of the inverted generator. The chart map is integral and injective, so lying over gives surjectivity. This proves finiteness and surjectivity of the relative Proj map. This proves the last statement without assuming that the absolute canonical rational map is a morphism on $X$.
\end{proof}

\begin{remark}
The common multiplier gives $A^\dagger\subseteq c_0^{-1}A$. For a non-Noetherian ring this alone does not imply module-finiteness. If $\beta$ is separable, $Q_\beta=1$, so the three algebras in \eqref{arith:eq:power-sandwich} agree even without finite generation.
\end{remark}

\begin{remark}[Why relative nefness is not part of the ring criterion]
For instance, take a smooth projective variety $Z$ of dimension $r>0$ with ample $K_Z$, an elliptic curve $B$, and the blowup $X\to Z\times B$ of a closed point in a special fibre. The arithmetic generic fibre is $Z_{k(B)}$, and $\kk(X)=r$ by the smooth blowup formula. The absolute and relative canonical algebras are unchanged by this blowup, and the relative canonical model is $Z\times B$. But $K_X$ has negative degree on a line in the exceptional projective space: its discrepancy is $r$. Thus $K_X$ is not relatively nef and cannot be semiample. The finite-generation assertion and the relative-model statement do not assert freeness on a nonminimal smooth model.
\end{remark}

\Needspace{5\baselineskip}
\begin{corollary}[Constant relative models in the semiample and ample cases]\label{arith:cor:actual-model}
Under the assumptions of Theorem~\ref{arith:thm:normalized-algebra}, if $K_{P_0}$ is semiample, then $A^{\dagger}$ is finitely generated over $k$ and
\[
 \operatorname{Proj}_{B'}\!\left(\bigoplus_{j\geq0}\widehat f_*\OO_{\widehat X}(j\widehat D)\right)
 \simeq (\operatorname{Proj}_k A^{\dagger})\times_k B'.
\]
If the raw base change $X'$ is normal, the full raw direct-image algebra is already constant in every degree. If $K_X$ is relatively ample, the raw family $X'$ itself is a product over $B'$ for the same isogeny (and so is its normalization). More generally, if $K_P$ is ample, the relative Proj of the raw pulled-back algebra is a product over $B'$, with no relative semiampleness assumption on $K_X$.
\end{corollary}
\begin{proof}
The semiample case and finite generation follow from Theorem~\ref{arith:thm:finite-gen}; the relative Proj of the normalized algebra is the first product in \eqref{arith:eq:model-sandwich}.

If $X'$ is normal, then $\nu$ is an isomorphism and \eqref{arith:eq:normalized-relative} is the asserted constancy of the raw algebra, which equals $A\otimes\OO_{B'}$ by taking global sections. This case includes smooth fibrations over the whole curve, even under an inseparable isogeny. For the remaining raw assertions, suppose $K_P$ is ample. Apply Ejiri's absolute weak positivity theorem \cite[Theorem 1.6(1) and Corollary 6.5(1)]{Ejiri24} with zero boundary. There is a dense open $B_0\subseteq B$ on which $K_X$ is relatively ample, and the total space is smooth, hence absolutely $F$-pure, with Cartier index one. In Corollary 6.5(1) we take $W=Y=B$, $S=B_0$, and a symmetric ample divisor on $B$, for which condition $(*)_0$ holds by Example 5.7. Since $f$ is flat over $B$, taking $a=l=0$ gives weak positivity over $B_0$ for all sufficiently large $j$. On a smooth projective curve this implies $\mu_{\min}(\mathcal E_j)\geq0$. Since $X$ is not big, Lemma~\ref{arith:lem:positive-arith} gives $\mu_{\max}(\mathcal E_j)\leq0$. Thus $\mathcal E_j=U_j$ in all sufficiently large degrees. A sufficiently divisible Veronese of the entire pulled-back relative section algebra is consequently the constant algebra $\bigoplus_{a\geq0}A_{ma}\otimes\OO_{B'}$ (flat base change for $H^0$ in each degree). This algebra is finitely generated by Theorem~\ref{arith:thm:finite-gen}, since $K_P$ is ample, and its relative Proj is the raw relative model. When $K_X$ is relatively ample, its Proj identifies with $X'$ itself.
\end{proof}

\subsection{From constant sections to semiampleness}\label{arith:subsec:nef-extension}
The complete generic system recovered above allows us to exclude horizontal components from a base locus. The following argument works for any nef Cartier divisor.

\begin{lemma}[Extending a free birational generic system]\label{arith:lem:nef-graph}
Let $g:V\to C$ be a projective surjection from a normal projective integral $k$-variety of dimension $r+1$ onto a smooth projective curve, with $r>0$. Let $D$ be a nef Cartier divisor with $\kk(V,D)=r$. Suppose that for some $m>0$ the restrictions of $H^0(V,mD)$ span a subsystem on the arithmetic generic fibre which is basepoint-free and defines a birational map onto its image over $k(C)$. Then $|mD|$ is basepoint-free on $V$.
\end{lemma}
\begin{proof}
Let $\mu:\widetilde V\to V$ be the normalization of the blow-up of the base ideal of $|mD|$, and let $Z_0$ be the reduced projective image of this system. Write
\[
 m\mu^*D\sim P+F,\qquad P=h^*\OO_{Z_0}(1),\qquad F\geq0,
\]
where $h:\widetilde V\to Z_0$ is the morphism defined by the moving system and $F$ is the effective Cartier divisor of the pulled-back base ideal. Basepoint-freeness on the arithmetic generic fibre implies $F$ is vertical over $C$. The dimension of $Z_0$ is exactly $r$: it is at least $r$ by the assumed generic birationality and at most $\kk(V,D)=r$. The morphism $(h,g\mu):\widetilde V\to Z_0\times C$ is dominant and birational, since its generic restriction over $C$ is birational onto the closed image, which must have dimension $r$ and hence fill $(Z_0)_{k(C)}$. Let $Z$ be the normalization of $Z_0$. The product $Z\times C$ is normal since $C$ is smooth over the perfect field $k$. It is finite birational over $Z_0\times C$. By normality the morphism factors through a projective birational morphism $\rho:\widetilde V\to Z\times C$. If $H$ is the pullback of $\OO_{Z_0}(1)$ to $Z$, it is ample and $P=\rho^*\operatorname{pr}_Z^*H$ as line classes.

Both $P$ and $m\mu^*D$ are nef. The top self-intersection of the latter is zero because $D$ is nef but not big. In dimension $r+1$, replacing one $P$ at a time by $m\mu^*D$ increases the mixed intersection: the difference is the intersection of the effective Cartier divisor $F$ with nef classes. Consequently
\[
 0\leq (m\mu^*D)P^r\leq(m\mu^*D)^{r+1}=0,
 \qquad F\cdot P^r=0.
\]
Here $P^{r+1}=0$ since it is pulled back from $Z$. Any vertical prime of $F$ that is not $\rho$-exceptional would map onto a fibre $Z\times\{c\}$ of $Z\times C\to C$. Its intersection with $P^r$ is positive, by projection formula and $H^r>0$; all other contributions are nonnegative. Thus $\rho_*F=0$. On curves contracted by $\rho$, the line $F\sim m\mu^*D-P$ is nef. The negativity lemma \cite[Lemma 3.39]{KM} for the projective birational morphism of normal varieties now gives $F\leq0$. Since $F\geq0$, we have $F=0$.

The pulled-back base ideal is the unit ideal. If all original sections vanished at any closed point of $V$, they would vanish at every point of its nonempty inverse image, contradicting this equality. Thus the original complete system has no base points. This proof needs no resolution of $V$ or of the indeterminacy locus by smooth models.
\end{proof}

\begin{theorem}[Semiampleness in the relatively nef equality case]\label{arith:thm:nef-extension}
Retain the assumptions of Theorem~\ref{arith:thm:normalized-algebra}, so $B$ is elliptic, $P$ has a regular projective birational model $P_0$ with $K_{P_0}$ nef and big, and $\kk(X)=r$. Suppose also that $K_X$ is $f$-nef. Then $K_X$ is semiample if and only if $K_P$ is semiample, equivalently if $K_{P_0}$ is semiample. If these conditions hold, write
\[
 W=\operatorname{Proj}_{B}\!\left(\bigoplus_{j\geq0} f_*\OO_X(jK_X)\right),\qquad
 Z=\operatorname{Proj}_k A^{\dagger}.
\]
For the same multiplication isogeny $\beta:B'\to B$ as in Theorem~\ref{arith:thm:normalized-algebra}, there is an isomorphism over $B'$
\begin{equation}\label{arith:eq:normalized-model-product}
 \operatorname{Norm}(W\times_B B')\simeq Z\times_k B'.
\end{equation}
In particular the relative canonical contraction exists, without assuming relative semiampleness of $K_X$ or the existence of a good minimal model of the total space at the outset. The normalized model in \eqref{arith:eq:normalized-model-product} is the relative model of the \emph{pulled-back} canonical line.
\end{theorem}
\begin{proof}
The necessity of generic semiampleness follows by restriction. Here $K_P$ is itself nef by relative nefness and big by the canonical ring comparison. The equivalence of semiampleness of $K_P$ and $K_{P_0}$ follows from equality of their canonical rings and the nef-big finite-generation criterion in Theorem~\ref{arith:thm:finite-gen}. For sufficiency, first note that $K_X$ is absolutely nef. Indeed, Mori's cone theorem for smooth projective varieties holds in arbitrary characteristic \cite{Mori326}; see \cite[Chapter 1, \S3]{KM}. If $K_X$ were not nef, there would be a $K_X$-negative rational curve. Every rational curve maps to a point of an elliptic curve, so it would contradict $f$-nefness. Hence $\widehat D=\widehat\pi^*K_X$ on the normal finite cover $\widehat X$ of Theorem~\ref{arith:thm:normalized-algebra} is nef. By finite descent, $\kk(\widehat X,\widehat D)=r$.

By hypothesis $L_Q=\OO_Q(\widehat D|_Q)$ is semiample and big: it is pulled back from the arithmetic generic canonical line via field extension and finite normalization. Take $m$ sufficiently divisible that $L_Q^m$ is generated and its complete system defines a birational morphism onto its image. Theorem~\ref{arith:thm:normalized-algebra} identifies the full space $H^0(Q,L_Q^m)$ with $A_m^{\dagger}\otimes_k k(B')$ by restriction of global sections on $\widehat X$. Lemma~\ref{arith:lem:nef-graph} applied to $\widehat f:\widehat X\to B'$ and $\widehat D$ proves that $|m\widehat D|$ is basepoint-free. Semiampleness descends through the finite surjection $\widehat\pi$, even though it need not be flat. In detail, fix a closed point $x\in X$ and choose a section of $m\widehat D$ nonvanishing at all points of the finite fibre over $x$ (avoid finitely many proper linear subspaces over the infinite field $k$). Its field norm is a section of $m\deg(\widehat\pi)K_X$: nonnegative orders descend by the valuation formula for norms. It is nonvanishing at $x$, since in a local trivialization the section and its inverse are units over the local base in the finite semilocal algebra above $x$. Their norms are integral over the normal local ring and inverse to one another, hence units there. Thus one fixed multiple of $K_X$ is globally generated. This argument does not identify $\widehat D$ with $K_{\widehat X}$.

The relative-model identification is now an immediate consequence of Theorem~\ref{arith:thm:finite-gen}. In the present semiample situation the relative Proj is also the Stein contraction associated with a sufficiently divisible free canonical multiple, and it is birational by bigness on the arithmetic generic fibre. The finite birational comparison \eqref{arith:eq:model-sandwich} identifies its normalized base change with $Z\times B'$ for the very same isogeny.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{arith:main:big}]
Corollary~\ref{arith:cor:birational-threshold} and Theorem~\ref{arith:thm:arith-product} give the dimension assertions and (1). For the same isogeny, Theorem~\ref{arith:thm:normalized-algebra} recovers the full normalized algebra. Theorem~\ref{arith:thm:finite-gen} identifies its coefficient ring with $A^\dagger$, proving the remaining assertions of (2) and all of (3). Theorem~\ref{arith:thm:nef-extension} gives (4).
\end{proof}

\section{Application to threefolds}\label{arith:sec:threefolds}
\begin{proof}[Proof of Corollary~\ref{arith:main:three-big}]
The field is kept equal to $K=k(B)$ throughout the minimization. We recall the regular-surface contraction argument for this special case of the existing surface theory; see \cite{TanakaMMP}. By Lemma~\ref{arith:lem:regular-invariant}, $P$ is regular and $K_P$ is big, so it admits an effective positive canonical multiple. If $K_P\cdot C<0$ for an integral curve $C$, write an effective canonical multiple as $mK_P\sim aC+E$ with $E\geq0$ not containing $C$. Distinct integral curves on a regular surface have nonnegative intersection, so $a>0$ and $aC^2=mK_P\cdot C-E\cdot C<0$. Write $L=H^0(C,\OO_C)$, $d=[L:K]$ and $g_C=\dim_LH^1(C,\OO_C)$. Adjunction gives
\[
 K_P\cdot C+C^2=2d(g_C-1).
\]
Both negative terms are integral multiples of $d$, by degree of a line bundle on the proper curve over its constant field. Here the adjunction formula is for the arithmetic Gorenstein curve $C$ (a Cartier divisor in the regular surface); its Euler characteristic over $K$ is $d(1-g_C)$, even if $L/K$ is inseparable. Hence $g_C=0$ and both intersections equal $-d$. The inverse normal line $M=\OO_C(-C)$ has degree one over $L$. Riemann--Roch gives $h^0(C,M)\geq2$ over $L$. A nonzero section has an effective Cartier zero divisor of degree one, and therefore its zero scheme is one reduced $L$-rational point. The space of sections vanishing at that point has dimension one, since the resulting degree-zero line is trivial. A second independent section thus gives a basepoint-free pencil, and the associated morphism to $\PP^1_L$ is finite of degree one. Normality of the target implies it is an isomorphism. Hence $C\simeq\PP^1_L$ with normal line $\OO(-1)$, an exceptional curve of the first kind. The contraction theorem (\cite[Tags 0C2M and 0C2N]{Stacks}) gives a projective regular surface over $K$, with the original surface the blowup of a regular closed point with residue field $L$. No separability of $L/K$ is needed. For the contraction $b:P\to P_1$, the pullback on numerical Cartier divisor spaces is injective by the projection formula, and all its classes have zero intersection with $C$. Since $C^2<0$, the Picard number strictly decreases. The canonical rings of the two regular models agree, by the blow-up formula or by applying the comparison of Lemma~\ref{arith:lem:regular-invariant} in both directions after spreading over the original curve. In particular the same effectivity and bigness argument applies at the next step. After finitely many contractions over $K$ we reach $P_{\min}$ with $K_{P_{\min}}$ nef. Its canonical divisor remains big. Imperfect-field surface abundance \cite{TanakaImperfect331} makes $K_{P_{\min}}$ semiample.

Apply Theorem~\ref{arith:main:big} on the original $X$ with $P_0=P_{\min}$. This proves all the asserted dimension, finite-generation and product conclusions without constructing a smooth total-space spread of the arithmetic minimal model. In the relatively nef elliptic equality case, Theorem~\ref{arith:thm:nef-extension} gives semiampleness on $X$ itself. Lemma~\ref{arith:lem:regular-invariant} also yields the geometric subadditivity inequality whenever the smooth projective model of the geometric generic normalization is used.
\end{proof}

\section{A genus-two example with distinct raw and normalized algebras}\label{arith:subsec:genus-two-example}
We adapt the curve in \cite[Section 3.1]{CEKZ} with $q=2$ and $m=5$ to an elliptic base. The resulting smooth projective surface realizes equality in Theorem~\ref{arith:main:big}. We compute the two coefficient rings and their conductor, and show that the smallest Frobenius power needed for descent can be strictly less than the inseparable degree of the chosen multiplication isogeny.

Let $k$ be algebraically closed of characteristic two. Take the smooth projective plane cubic $B$ with affine equation $b^2+b=t^3$. Its invariant differential $dt$ is regular and nowhere zero, by adjunction for the plane cubic (on the affine chart the derivative with respect to $b$ is one). In particular $t$ is not a square in $K=k(B)$. The arithmetic curve of interest is
\[
 u^2=x^5+t.
\]
We first construct its regular projective family over all of $B$. At any point of $B$, use a uniformizer $a$ and write the Laurent expansion of $t$. Regularity of $dt$ implies that every negative exponent with nonzero coefficient is even: a negative odd exponent would contribute a pole to $dt$. The finite principal part is therefore a square, as $k$ is perfect. Subtract the square of a rational function with this principal part. After shrinking a neighbourhood $U_i$ of the point, we have $t_i=t-h_i^2$ regular on $U_i$, with $h_i\in K$ and $dt_i=dt$. Choose finitely many such opens covering $B$. On overlaps $h_i+h_j$ is regular, since its square is $t_i+t_j$ and the local rings of $B$ are integrally closed.

Over $U_i$ take the two charts of a finite flat double cover of $\PP^1\times U_i$ given by
\begin{equation}\label{arith:eq:genus-two-charts}
 u_i^2=x^5+t_i,\qquad v_i^2=y+t_i y^6,
 \qquad y=x^{-1},\quad v_i=y^3u_i.
\end{equation}
The equations agree where $xy=1$. For different base opens glue by $u_j=u_i+h_i+h_j$ and $v_j=v_i+(h_i+h_j)y^3$. These translations respect both equations, the transitions in $x,y$, and the cocycle condition. Each chart algebra is free of rank two over the indicated affine chart of $\PP^1\times U_i$, so the resulting map $X\to\PP^1\times B$ is finite flat; $X$ is projective over $k$. The first equation defines a smooth $k$-scheme because its differential has the nowhere-zero base component $dt_i$. For the second equation the derivative with respect to $y$ is one in characteristic two. Thus $X$ is smooth, and $f:X\to B$ is flat and projective. Its geometric generic fibre is integral: over an algebraic closure of $K$, translation by a square root of $t_i$ yields the integral cusp $U^2=x^5$, together with the smooth chart at infinity. Flatness and generic integrality give integrality of the total space. The connected generic constants and the normality of $B$ give $f_*\OO_X=\OO_B$ by Stein factorization.

Let $F:B_1=B^{(-1)}\to B$ be the relative Frobenius from the inverse twist. Choose $s\in k(B_1)$ with $s^2=F^*t$, and put $s_i=s-F^*h_i$. Because $s_i^2=F^*t_i$, each $s_i$ is regular over the inverse image of $U_i$. The translated coordinates $U=u_i-s_i$ and $V=v_i-y^3s_i$ on the base change agree on overlaps and satisfy $U^2=x^5$ and $V^2=y$, with $V=y^3U$. These are equations over $k$. Denote the resulting integral projective Gorenstein curve by $C$. We obtain an actual isomorphism
\[
 X\times_B B_1\simeq C\times_k B_1.
\]
Its normalization is $\PP^1_z\times B_1$, since the map $x=z^2$, $U=z^5$, $y=z^{-2}$, $V=z^{-1}$ normalizes the cusp and is an isomorphism at infinity. As $[2]_B$ factors through $F:B^{(-1)}\to B$, the same raw and normalized products are obtained after the multiplication isogeny $\beta=[2]_B:B'=B\to B$. With the point at infinity as origin, inversion on $B$ is $(t,b)\mapsto(t,b+1)$. Thus no affine point is fixed by inversion and $B[2](k)$ consists only of the origin. As the degree of the multiplication-by-two isogeny is four and its separable degree is the number of geometric kernel points, $[2]_B$ is purely inseparable of degree four. In particular $Q_\beta=4$. We henceforth use this isogeny and the notation $X'$, $\widehat X$, $\widehat D$ of Theorem~\ref{arith:thm:normalized-algebra}.

For clarity, the canonical degree and the entire section calculation can be made on $C$. Its normalization $n:\PP^1\to C$ has local coordinate algebra $k[z^2,z^5]\subset k[z]$ at the finite chart; at infinity it is an isomorphism. The quotient has basis represented by $z$ and $z^3$, so the normalization exact sequence gives $p_a(C)=2$. The curve is Gorenstein by its two hypersurface charts. A rational section of its dualizing line is
\[
 \theta=\frac{dU}{x^4}=z^{-4}\,dz.
\]
The first expression is the hypersurface-adjunction generator on the whole finite chart, including the cusp, with the displayed equality understood on the smooth function field. At infinity, with parameter $V=z^{-1}$, it equals $V^2dV$ in characteristic two. It has divisor $2[\infty]$ as a rational section of $\omega_C$; in particular $n^*\omega_C\simeq\OO_{\PP^1}(2)$. Equivalently, the conductor has exponent four at $z=0$, and the pulled-back dualizing line is the dualizing line on $\PP^1$ with this conductor correction.

The original morphism $f$ is flat Gorenstein and $\omega_B\simeq\OO_B$. Relative dualizing lines commute with this flat base change, giving
\[
 \OO_{X'}(\pi^*K_X)\simeq \operatorname{pr}_C^*\omega_C,
 \qquad
 \OO_{\widehat X}(\widehat D)\simeq \operatorname{pr}_{\PP^1}^*\OO_{\PP^1}(2).
\]
All geometric fibres of $f$ have arithmetic genus two, since they become $C$ by the same coordinate translation. In particular the arithmetic generic fibre $P$ is a regular projective genus-two curve with ample $K_P$, and $K_X$ is relatively ample by the fibrewise ampleness criterion. Apply Lemma~\ref{lem:finite} to the finite surjection $\widehat X\to X$ between normal varieties. The product calculation gives $\kk(X)=\kk(\widehat X,\widehat D)=1$. Thus this is an equality case with $r=1$. Notice that $K_{\widehat X}$ restricts to $\OO_{\PP^1}(-2)$ on the normalized fibre, unlike $\widehat D$.

Flat base change and the raw product identify the pullbacks of all $\mathcal E_j$ with trivial bundles, so each nonzero $\mathcal E_j$ is semistable of degree zero (a positive-slope subbundle would pull back to one of a trivial bundle). Hence $U_j=\mathcal E_j$, and this $\beta$ is an admissible simultaneous trivializing isogeny. The coefficient algebras can now be computed without invoking the recovery theorem. Using $\theta$ to record degree one, one obtains
\begin{align*}
 A_j &= \operatorname{span}_k\{z^i\theta^j: 0\leq i\leq 2j,\ i\in\langle 2,5\rangle\},\\
 A^\dagger_j &= \operatorname{span}_k\{z^i\theta^j: 0\leq i\leq 2j\}.
\end{align*}
Indeed the coefficient of a section on the finite chart must lie in $k[z^2,z^5]$, and regularity at infinity bounds its degree by $2j$. After normalization the finite chart is $k[z]$. In the last formula we use the notation $A^\dagger$ consistently with Theorem~\ref{arith:thm:finite-gen}: the displayed normalized section ring is the normal second Veronese ring of a polynomial ring in two variables. Its fraction field equals that of $A$, since $z=(z^5\theta^3)/(z^4\theta^3)$ and $\theta\in A_1$. Every element of the normalized ring has square in $A$; for a homogeneous element this follows by doubling all the exponents, and for a sum it follows from characteristic two. Thus it is integral over $A$, and is exactly the integral closure of $A$ in its fraction field. Moreover $z^4\theta^2$ is a uniform nonzero homogeneous conductor element: all exponents at least four belong to $\langle2,5\rangle$. In particular
\[
 \dim_k A_j=2j-1,\qquad \dim_k A^\dagger_j=2j+1\quad (j\geq2),
 \qquad A\subsetneq A^\dagger.
\]
The two rings also admit simple presentations. Put $a=\theta$, $b_1=z^2\theta$, $c=z^5\theta^3$, and $d=z\theta$, using $b_1$ to distinguish the ring generator from the coordinate $b$ on the base. Then
\[
 A\simeq k[a,b_1,c]/(c^2-ab_1^5),\qquad
 A^\dagger\simeq k[a,b_1,d]/(d^2-ab_1),
\]
where $\deg a=\deg b_1=\deg d=1$ and $\deg c=3$. The inclusion is given by $c\mapsto b_1^2d$ and the identity on $a,b_1$. Indeed, all even exponents in the displayed basis of $A_j$ are obtained using $a,b_1$, and the odd exponents are of the form $5+2h$ with $h\geq0$, hence are obtained using one factor $c$. The two classes $1,c$ form a free basis over $k[a,b_1]$, since the corresponding monomials have distinct parity in the exponent of $z$. This proves the first presentation; the same argument with $d$ proves the second. In particular
\[
 A=k[a,b_1]\oplus b_1^2d\,k[a,b_1],\qquad
 A^\dagger=k[a,b_1]\oplus d\,k[a,b_1].
\]
The conductor ideal in $A^\dagger$ is exactly $b_1^2 A^\dagger$: membership in the conductor requires both an element and its product with $d$ to belong to $A$, which by these decompositions is equivalent to divisibility of both coefficients by $b_1^2$. Also $(A^\dagger)^2\subseteq A$ in the Frobenius-power sense, since the square of $d$ is $ab_1$. The generator $d$ does not belong to $A$. Consequently the smallest Frobenius power $2^h$ for which $(A^\dagger)^{2^h}\subseteq A$ is $2$, whereas the bound furnished by Theorem~\ref{arith:thm:finite-gen} for $\beta=[2]_B$ is $Q_\beta=4$. The conductor and the improved power bound are thus visible directly in the presentations. The raw algebra itself is constant in this example, while its normalization is strictly larger. This shows why rank density alone does not describe the normalized section algebra.

Finally, no finite separable extension of $K$ can make $P$ birational to a constant projective curve. Indeed a separable extension preserves regularity of $P$, whereas its geometric normalization is rational and its geometric fibre is nonnormal. A constant projective curve can be replaced birationally by its smooth normalization over $k$; regular proper birational curves over a field are isomorphic. An isomorphism with such a smooth constant curve would force geometric smoothness, a contradiction. Thus the inseparable stage is essential even for birational constancy in this example. All closed fibres are reduced, so the failure of normality after $F$ comes from the generic fibre, not from vertical multiplicities. This is consistent with Lemma~\ref{arith:lem:normal-cover}. No local stability or nodal-fibre condition is asserted for this cuspidal example.

\appendix
\section{Further comparisons of the relative canonical model}\label{arith:sec:appendix-model}
The results in this appendix refine the finite model comparison of Theorem~\ref{arith:thm:finite-gen}. None is used to prove the main subadditivity, normalized-algebra, finite-generation or semiampleness assertions.

\subsection{The \'etale stage and the exact normal-product criterion}\label{arith:subsec:etale-model}
The inseparable degree in the power bound also controls the relative model before the radicial part of the isogeny. It is useful to separate two questions: whether the relative model is a normal product after the whole isogeny, and whether the radicial part can be omitted. The former is a normality question at both horizontal and vertical codimension-one points, whereas the latter is a question of infinitesimal automorphisms.

\begin{theorem}[The relative model on the \'etale stage]\label{arith:thm:etale-stage}
Keep the equality-case hypotheses of Theorem~\ref{arith:thm:finite-gen}, and assume its five equivalent finiteness conditions. Factor $\beta$ as
\[
 B'\xrightarrow{\gamma} B_s\xrightarrow{\alpha}B,
\]
where $\alpha$ is finite \'etale and $\gamma$ is radicial of degree $Q_\beta$. Let $X_s=X\times_B B_s$, let $f_s:X_s\to B_s$ be the projection, and put $D_s=K_{X_s}\sim\alpha_X^*K_X$ (where $\alpha_X:X_s\to X$ is the projection). Define
\[
 R_s=\bigoplus_{j\geq0}H^0(X_s,jD_s),\quad
 \mathcal R_s=\bigoplus_{j\geq0}(f_s)_*\OO_{X_s}(jD_s),\quad
 Z_s=\operatorname{Proj}_k R_s,\quad W_s=W\times_B B_s.
\]
There are finite inclusions, compatible with grading,
\begin{equation}\label{arith:eq:etale-sandwich}
 (A^\dagger)^{Q_\beta}\subseteq R_s\subseteq A\subseteq A^\dagger,
 \qquad R_s\otimes_k\OO_{B_s}\subseteq\mathcal R_s.
\end{equation}
Here finiteness of the first inclusion means module-finiteness over the power subring. Every local section of $\mathcal R_s$ has $Q_\beta$-th power in the image of $R_s\otimes_k\OO_{B_s}$. Consequently the natural finite surjection
\begin{equation}\label{arith:eq:etale-univ}
 W_s\longrightarrow Z_s\times_k B_s
\end{equation}
is a universal homeomorphism between normal projective integral varieties. On their function fields the inclusion has purely inseparable exponent at most $h$ where $Q_\beta=p^h$; on the affine charts defined by homogeneous sections of $R_s$, the same $Q_\beta$-power bound holds for regular functions. In particular, if $\gamma$ has degree one, the map is an isomorphism. The conclusion concerns the relative model, not the entire raw total space.

Let $G=\ker(\alpha)(k)$, acting on $B_s$ by translations and on $Z_s$ by the canonical section action. With $Z_0=\operatorname{Proj}_k R$, the finite morphism $W\to Z_0\times B$ of Theorem~\ref{arith:thm:finite-gen} factors as
\begin{equation}\label{arith:eq:separable-radicial-factor}
 W\longrightarrow (Z_s\times_k B_s)/G\longrightarrow Z_0\times_k B.
\end{equation}
The first map is a finite universal homeomorphism of exponent at most $h$ and the second is finite and generically separable. Its generic degree is $|G/\ker(G\to\operatorname{Aut}(Z_s))|$. Both the intermediate variety and the target are normal. Thus the separable and purely inseparable parts of the relative-model comparison are separated on the original base.
\end{theorem}
\begin{proof}
The total space $X_s$ is smooth, since $\alpha_X$ is finite \'etale, and integral by flatness and geometric integrality of the generic fibre. Choose the compatible identification of canonical lines furnished by the \'etale map. The proof of Lemma~\ref{arith:lem:bounded-powers} sends every $Q_\beta$-th power of a section on $\widehat X$ to a section on $X_s$. By \eqref{arith:eq:normalized-global} this proves the first containment in \eqref{arith:eq:etale-sandwich}; the other two are pullbacks of sections. Since $A^\dagger$ is finitely generated over the perfect field $k$, it is finite over $(A^\dagger)^{Q_\beta}$; each intermediate algebra is a submodule of this finite module over the Noetherian power subring. Hence each indicated inclusion is finite, and each intermediate algebra is finitely generated. The section ring $R_s$ is normal by the valuation description of full section rings used in Theorem~\ref{arith:thm:finite-gen}.

Flat base change gives $\gamma^*\mathcal R_s=\mathcal R'$. Over $B'$ we therefore have
\[
 R_s\otimes_k\OO_{B'}\subseteq A\otimes_k\OO_{B'}
 \subseteq\gamma^*\mathcal R_s\subseteq A^\dagger\otimes_k\OO_{B'}.
\]
The last algebra is finite over the first, and its $Q_\beta$-th powers lie in the first (expand finite sums with regular coefficients using the Frobenius identity). Thus the inclusion $R_s\otimes_k\OO_{B_s}\to\mathcal R_s$ is injective and module-finite by faithful flat descent along $\gamma$. For a local section of $\mathcal R_s$, membership of its power in the smaller algebra can likewise be tested in the quotient module after this faithfully flat pullback; its image there is zero. This proves the asserted power inclusion on the original \'etale stage, not just after extending its coefficient field.

The power inclusion makes the radicals of the extended irrelevant ideals agree. On the affine charts of the two relative Proj's obtained by inverting a positive-degree element $s$ of $R_s$, an element $a/s^n$ of degree zero has $Q_\beta$-th power $a^{Q_\beta}/s^{nQ_\beta}$ in the smaller degree-zero algebra. These finite inclusions are integral and radicial, hence give finite universal homeomorphisms by the usual power criterion (\cite[Tag 0BRA]{Stacks}). This also proves the field exponent bound. The relative Proj of $\mathcal R_s$ is $W_s$ by flat base change. Both $R_s$ and, on every affine open of $B_s$, the section algebra defining $\mathcal R_s$ are normal: use the same Gauss valuation argument on the corresponding normal open total space. Their Proj's are normal, and $Z_s\times B_s$ is normal over the perfect field. Finally $Q_\beta=1$ forces equality of the graded algebras, hence the isomorphism. No birationality of \eqref{arith:eq:etale-univ} is asserted when $Q_\beta>1$.

The finite \'etale isogeny $\alpha$ is a $G$-torsor. The canonical identification on $X_s$ is equivariant for its deck transformations. Descent of sections along this torsor gives $R_s^G=R$ degree by degree, including when $p$ divides $|G|$. Since $R_s$ is finite over $R$ (or by the usual finite-group integral equations), the finite morphism $Z_s\to Z_0$ is the quotient by $G$. For example, on the standard affine opens associated to positive-degree invariants, localization and taking the degree-zero part commute with taking invariants; these opens cover by the integral graded inclusion. It follows that $k(Z_0)=k(Z_s)^G$. The induced action on $k(Z_s)$ has the same kernel as the action on the integral variety $Z_s$ by separatedness. By the fixed-field theorem for finite groups, the extension $k(Z_s)/k(Z_0)$ is separable of degree $|G/\ker(G\to\operatorname{Aut}(Z_s))|$, without an assumption of tame order.

The diagonal quotient $(Z_s\times B_s)/G$ is the associated family over the \'etale torsor; it exists by finite-group quotient construction for projective varieties (equivalently descend a tensor product of the translates of an ample line). Its pullback to $B_s$ is $Z_s\times B_s$ and it is normal by \'etale descent. The morphism \eqref{arith:eq:etale-univ} is $G$-equivariant by its construction from absolute sections. It therefore descends to the first map in \eqref{arith:eq:separable-radicial-factor}; finiteness, universal injectivity and surjectivity descend, and the power bound on functions can be checked after the faithfully flat \'etale pullback. The second map is finite and becomes $Z_s\times B_s\to Z_0\times B_s$ on that cover. The extension of function fields of the latter has the same degree and separability as $k(Z_s)/k(Z_0)$, because the independent curve factor over the algebraically closed field gives a regular field extension of $k(Z_0)$. Degree and generic separability can also be checked after the \'etale base change, so the claimed degree follows. The composite is the map induced by the original absolute sections. This proves \eqref{arith:eq:separable-radicial-factor}.
\end{proof}

Benozzo and Posva \cite{BP2026} study the behaviour of local stability under finite flat base change. Here we only need a criterion for normality. At horizontal divisors it tests the changed generic fibre, while at vertical divisors it tests the multiplicities of the original closed fibres.

\begin{lemma}[Normality under a radicial base change of a curve]\label{arith:lem:normal-cover}
Let $g:V\to C$ be a dominant morphism from a normal integral variety onto a smooth curve over the algebraically closed field $k$, with geometrically integral generic fibre. Let $C'\to C$ be a finite purely inseparable morphism of smooth curves of degree $q=p^e>1$. For the integral raw base change $V'=V\times_C C'$, the following are equivalent:
\begin{enumerate}
\item $V'$ is normal;
\item the generic fibre of $V'$ over $C'$ is normal and every closed fibre of $g$ is generically reduced (every prime component has multiplicity one).
\end{enumerate}
In particular geometric normality of the generic fibre and multiplicity one in all closed fibres imply normality after any finite isogeny of smooth elliptic curves. Generic normality alone is not the local normality criterion at vertical divisors.
\end{lemma}
\begin{proof}
The morphism $g$ is flat because $V$ is integral and $C$ is a regular curve. The raw base change is integral by flatness and geometric integrality of the generic fibre. The map $V'\to V$ is finite flat and radicial. In particular the dimensions of the local rings at corresponding points agree, and the local flat depth formula (the local fibres are zero-dimensional) shows that Serre's condition $S_2$ is preserved. Thus $V'$ is normal exactly when it satisfies $R_1$.

At primes dominating the base, $R_1$ is precisely regularity at the codimension-one points of the generic fibre. This fibre is itself $S_2$ by localization, so the horizontal condition is exactly its normality. At a vertical prime $F$ on $V$, the local ring $R=\OO_{V,\eta_F}$ is a DVR with uniformizer $t$. Let $c=g(F)$ and $c'$ be its unique inverse image. Since $k$ is perfect, $k(C)=k(C')^q$ inside $k(C')$: the inclusion of the right side follows from pure inseparability of degree $q$, and equality follows from $[k(C'):k(C')^q]=q$. Thus we may choose uniformizers $v$ at $c'$ and $w$ at $c$ with pullback $w=v^q$. The local extension of curve DVRs is generated by $v$, since the Eisenstein ring defined by $v^q-w$ is a DVR with the same fraction field. At the vertical prime of $V'$ the local ring is consequently the localization of
\[
 R[v]/(v^q-\varepsilon t^m),\qquad \varepsilon\in R^\times,
 \qquad m=\operatorname{ord}_F(g^*w)>0,
\]
at its unique maximal ideal $(t,v)$. If $m=1$, this ideal is generated by $v$, so the one-dimensional local ring is regular. If $m>1$, the relation lies in the square of the maximal ideal of the regular local ambient ring $R[v]_{(t,v)}$, and the cotangent space of the quotient has dimension two. The local ring is then not regular. Thus $R_1$ at all vertical primes is equivalent to multiplicity one. This argument does not assume a perfect residue field at the generic point of $F$.

For the last assertion, factor the isogeny into a finite \'etale stage followed by a radicial stage. Normality is preserved by \'etale base change, multiplicities of the closed fibres are unchanged (the closed residue fields are $k$), and geometric normality gives normality of the generic fibre after the radicial stage. Apply the proved criterion. If the isogeny is \'etale there is nothing further to check.
\end{proof}

\begin{theorem}[When the raw relative model is a normal product]\label{arith:thm:normal-product}
Under the hypotheses of Theorem~\ref{arith:thm:etale-stage}, the following conditions are equivalent:
\begin{enumerate}
\item $W\times_B B'$ is normal;
\item $W\times_B B'\simeq Z^\dagger\times_k B'$ by the normalization map in \eqref{arith:eq:model-sandwich};
\item the arithmetic generic fibre $W_\eta$ of the relative canonical model is geometrically normal, and every closed fibre of $W\to B$ is generically reduced;
\item every geometric fibre of $W\to B$ is normal.
\end{enumerate}
If these conditions hold and $H^0(Z^\dagger,\mathcal T_{Z^\dagger/k})=0$, then already
\begin{equation}\label{arith:eq:etale-product}
 W\times_B B_s\simeq Z^\dagger\times_k B_s.
\end{equation}
Here $\mathcal T_{Z^\dagger/k}=\mathcal Hom(\Omega^1_{Z^\dagger/k},\OO_{Z^\dagger})$; smoothness of $Z^\dagger$ is not needed. Thus a finite \'etale isogeny suffices for the actual model product in the absence of infinitesimal automorphisms, once the normal-product criterion holds. No analogous assertion about the triviality of every graded piece after $\alpha$ alone is implicit in \eqref{arith:eq:etale-product}.
\end{theorem}
\begin{proof}
Theorem~\ref{arith:thm:finite-gen} proves (1)$\Leftrightarrow$(2), since the source of the normalization map is a normal product. The product has geometrically normal fibres, a property which descends from field extension on every fibre of the faithfully flat cover $B'\to B$. Thus (2)$\Rightarrow$(4), and (4)$\Rightarrow$(3) is immediate. For (3)$\Rightarrow$(1), $W$ is normal by the local section-ring argument of Theorem~\ref{arith:thm:etale-stage}; it is integral and its generic fibre is birational to $P$ by bigness of $K_P$. That fibre is geometrically integral because its function field is the same regular extension of $K$ and the variety is integral. If the isogeny is \'etale, normality follows immediately from preservation of normality under \'etale base change. Otherwise apply Lemma~\ref{arith:lem:normal-cover} after the \'etale stage. Geometric normality of $W_\eta$ is stronger than ordinary normality of the arithmetic canonical model, which holds independently of (3).

For the last assertion, fix the isomorphism in (2) and view it as a trivialization of $W_s$ after the finite faithfully flat cover $\gamma:B'\to B_s$. On the double overlap $T=B'\times_{B_s}B'$ its two pullbacks differ by a $T$-automorphism of $Z^\dagger\times_k T$. The diagonal $B'\to T$ is a closed immersion with nilpotent defining ideal: $\gamma$ is radicial and the double overlap is of finite type, so its diagonal is a homeomorphism on underlying spaces. The two trivializations agree on this diagonal. Hence their difference is the identity modulo a nilpotent ideal of the base.

We give the elementary rigidity argument to account for nonreduced double overlaps. If $J\subseteq\OO_T$ is the nilpotent diagonal ideal, induction on its powers reduces to an automorphism which is the identity modulo a square-zero ideal $I$ pulled back from the base. Over an affine open $\operatorname{Spec} S$ of the corresponding thickened base, its difference from the identity defines an $S$-linear derivation of the product structure sheaf into $\OO_{Z^\dagger}\otimes_k I$. Such global derivations form
\[
 \operatorname{Hom}_{\OO_{Z^\dagger}}(\Omega^1_{Z^\dagger/k},\OO_{Z^\dagger}\otimes_k I)
 =H^0(Z^\dagger,\mathcal T_{Z^\dagger/k})\otimes_k I=0,
\]
where the equality follows from finite presentation of the differential sheaf, quasi-compactness and quasi-separatedness, and exactness of tensoring vector spaces over $k$ (or by writing $I$ as a direct sum of copies of $k$). The derivation is zero, so the automorphism is the identity at the next thickening. Nilpotence terminates the induction. It follows that the two pullbacks of the chosen trivialization agree on the entire double overlap. Faithfully flat descent for morphisms gives an isomorphism over $B_s$, proving \eqref{arith:eq:etale-product}. This argument does not replace an infinitesimal automorphism group by its reduced subgroup.
\end{proof}

\begin{corollary}[Full raw algebra with reduced divisorial fibres]\label{arith:cor:raw-normality}
In the equality case of Theorem~\ref{arith:thm:normalized-algebra}, assume that $P$ is geometrically normal and every closed fibre of $X\to B$ is generically reduced. Then the raw base change $X'$ is normal and
\[
 \bigoplus_{j\geq0}\beta^*\mathcal E_j
 \simeq A\otimes_k\OO_{B'}=A^\dagger\otimes_k\OO_{B'},\qquad \mathcal E_j=U_j\quad(j\geq0).
\]
In particular every nonzero untwisted canonical direct image is numerically flat, with no finite-generation hypothesis. If $K_{P_0}$ is semiample, the raw relative canonical model is a normal product. If $K_X$ is relatively ample, the raw total space is a normal product.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{arith:lem:normal-cover} to $X$, including its \'etale reduction. The normalized and raw spaces coincide, so Theorem~\ref{arith:thm:normalized-algebra}, flat base change and global sections over $B'$ give the asserted equality of algebras. The equality of ranks then makes the saturated zero-slope subbundle equal to the whole direct image, by torsion-freeness of its quotient. The model consequences follow by Theorem~\ref{arith:thm:finite-gen} and the relative Proj construction. The multiplicity-one condition is essential to the local normality test for a genuinely inseparable base change; no claim that geometric normality of $P$ alone suffices is used.
\end{proof}

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author is responsible for the independent verification of the
mathematical statements, proofs, and references and for the final
content of the manuscript.

\end{document}